\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A computer-assisted sufficient condition for Edwards-Anderson order in the square-lattice +-J model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, random-bond Ising model, Peierls argument, contour counting, transfer matrix, computer-assisted proof}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{certificate}[theorem]{Certificate}
\newtheorem{afact}{Fact}[section]
\newtheorem{alemma}[afact]{Lemma}
\newtheorem{aproposition}[afact]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{aremark}[afact]{Remark}
\numberwithin{equation}{section}
\newenvironment{lemmaletter}[1]{\renewcommand{\thetheorem}{#1}\begin{lemma}}{\end{lemma}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\qEA}{q_{\rm EA}}
\newcommand{\dataavailability}{The certificate data (the witness vector of
Certificate~\ref{cert:main}, compressed, with the SHA-256 sums of its raw and compressed forms) and the
programs (the generator, the separately written verifier and the exact scalar checkers), with run
scripts and the logs of a complete regeneration and verification, are in the companion data record
\cite{CertData} (\href{https://doi.org/10.5281/zenodo.24059145}{doi:10.5281/zenodo.24059145}, MIT
license).}

\title{A computer-assisted sufficient condition for Edwards--Anderson order\\
in the square-lattice $\pm J$ model}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24059073}{doi:10.5281/zenodo.24059073}}

\begin{document}
\maketitle

\begin{abstract}
Consider the zero-field nearest-neighbor Ising model on the square lattice with independent
couplings $J_e\in\{-1,+1\}$, where $p=\Pp(J_e=+1)$. We give a computer-assisted sufficient
condition for a positive thermodynamic Edwards--Anderson response: $p\ge0.9537$ and inverse
temperature $\beta\ge10^6$. The proof combines local contour-flip estimates, a gauge transformation
applied to one checkerboard class, and a finite-memory matrix retaining correlations within
transformed bond stars. The local estimates are an arm-flip family at contour corners (Lemma~A),
strict local deformations of the contour (Lemma~S) and cap flips; one constant, the
sign-monotonicity ratio \eqref{eq:R} of the weight, is established by an exact finite computation
rather than by hand. A positive integer vector certifies every row of a $453{,}233{,}520$-state
rational matrix below a contraction factor $0.9999$, and two exact verifiers accept it with the
same maximum row ratio. A favorable finite patch converts contour summability into positive mean
overlap for a specified disorder-dependent boundary. Convexity then gives a boundary-independent
thermodynamic order parameter; compactness and ergodicity give almost-sure Gibbs nonuniqueness at
each fixed temperature in the stated range. The conclusion does not distinguish a ferromagnet from
a phase with zero magnetization and nonzero overlap.
\end{abstract}

\smallskip


\section{Model and precise conclusion}\label{sec:model}

Let $E(\Z^2)$ be the nearest-neighbor edges. The variables $J_e$ are independent with
probabilities $p$ and $1-p$ for $+1$ and $-1$, respectively. For a rectangular box $\Lambda$,
prescribe spins $b_x\in\{-1,+1\}$ outside the box, and set
\begin{equation}\label{eq:H}
H^b_{\Lambda,J}(\sigma)
=-\sum_{\{x,y\}:\,\{x,y\}\cap\Lambda\ne\varnothing}
J_{xy}\bar\sigma_x\bar\sigma_y,
\qquad
\bar\sigma_x=\begin{cases}\sigma_x,&x\in\Lambda,\\b_x,&x\notin\Lambda.\end{cases}
\end{equation}
Write $\mu^b_{\Lambda,J}$ for its Gibbs measure at inverse temperature $\beta$. For two replicas
with the same disorder and boundary, define
\begin{equation}\label{eq:Q}
Q_\Lambda=\frac1{|\Lambda|}\sum_{x\in\Lambda}\sigma_x\tau_x,
\qquad
H^{(2),b}_{\Lambda,J,\lambda}
=H^b_{\Lambda,J}(\sigma)+H^b_{\Lambda,J}(\tau)
-\lambda\sum_{x\in\Lambda}\sigma_x\tau_x.
\end{equation}
At $\lambda=0$ the replicas are independent conditional on $J$. Let
\begin{equation}\label{eq:P}
P(\beta,\lambda)=\lim_{\Lambda\uparrow\Z^2}
\frac1{|\Lambda|}\E\log Z^{(2),b}_{\Lambda,J}(\beta,\lambda),
\quad f^{(2)}=-P/\beta,
\quad \qEA=-\partial_{\lambda+}f^{(2)}(\beta,0).
\end{equation}
Section~\ref{sec:response} establishes the existence and boundary independence needed here. This
thermodynamic definition agrees with the response formulation discussed by
Itoi--Mukaida--Tasaki~\cite{IMT2024}, who credit the derivative identity to van Enter--Griffiths~\cite{vEG1983}.

\begin{theorem}\label{thm:main}
Suppose
\begin{equation}\label{eq:hyp}
p\ge p_0:=\frac{9537}{10000},\qquad \beta\ge10^6.
\end{equation}
Then $\qEA>0$. More explicitly, for the gauge boundary $b=\eta(J)$ defined in
Section~\ref{sec:gauge}, there is $c_0=c_0(p,\beta)>0$ such that square boxes satisfy
\begin{equation}\label{eq:overlap}
\liminf_{\Lambda\uparrow\Z^2}\E\langle Q_\Lambda\rangle_{J,b,0}
\ge c_0,
\qquad
\liminf_{\Lambda\uparrow\Z^2}\E\langle Q_\Lambda^2\rangle_{J,b,0}
\ge c_0^2,
\qquad \qEA\ge c_0.
\end{equation}
For each fixed $\beta$ satisfying \eqref{eq:hyp}, almost every realization of the original iid
disorder has more than one infinite-volume Gibbs state.
\end{theorem}

The statement is about the square lattice. It does not, by itself, assert the same numerical bound
for every dimension $d\ge2$. For bond magnitude $J_*>0$, replace the temperature condition by
$\beta J_*\ge10^6$. The proof does not give a useful size for $c_0$, a sharp transition
temperature, ordinary-plus-boundary magnetization, or a zero-magnetization spin-glass phase. The
thermodynamic derivative is independent of boundary conditions; the uncoupled finite-volume overlap
assertion in \eqref{eq:overlap} uses the stated boundary.

\section{Gauge transformation and elementary contour facts}\label{sec:gauge}

Color the primal lattice black and white. At each black vertex $v$, set $\eta_v=-1$ if at least
three of its four original incident couplings are negative, and set $\eta_v=+1$ otherwise. Set
$\eta_v=+1$ at white vertices. Define
\begin{equation}\label{eq:gauge}
J'_{uv}=\eta_uJ_{uv}\eta_v,\qquad \sigma'_v=\eta_v\sigma_v.
\end{equation}
Then $J'_{uv}\sigma'_u\sigma'_v=J_{uv}\sigma_u\sigma_v$. Original boundary $b=\eta$ becomes plus
boundary. Moreover $\sigma_x\tau_x=\sigma'_x\tau'_x$, so overlap and squared one-point
magnetization are invariant. The original edge sets incident to different black vertices are
disjoint. Consequently the transformed four-bond stars are independent, although bonds within each
star are correlated.

For now fix any couplings and use plus boundary, extending the spins by $+1$ outside a
rectangular box. For a simple dual polygon $\gamma$, let $H_\gamma$ be its crossed primal edge set,
let $E_\gamma$ be the event that all those edges have disagreeing endpoint spins, and put
$S_\gamma=\sum_{e\in H_\gamma}J_e$.

\begin{lemma}[contours and interior flip]\label{lem:contour}
If the spin at $x$ is negative, at least one simple dual polygon surrounding $x$ satisfies
$E_\gamma$. If $E_\gamma$ is nonempty, flipping the primal interior of $\gamma$ is allowed and
\begin{equation}\label{eq:interior}
\mu(E_\gamma)\le f_\beta(S_\gamma)
:=\frac1{1+e^{2\beta S_\gamma}}
\le e^{-2\beta S_\gamma}.
\end{equation}
\end{lemma}

\begin{proof}
The dual disagreement graph is finite with even degrees. Decompose its edges into simple cycles. A
path from a negative spin to the exterior plus region crosses an odd number of disagreement edges,
so at least one cycle encloses the spin. A polygon supporting $E_\gamma$ cannot enclose a fixed
exterior site: the complement of a rectangle is connected to infinity through fixed plus sites,
whereas such a path would have to cross a disagreement edge. The interior flip maps $E_\gamma$
injectively to the event that all crossed edges agree, increasing Boltzmann weight by
$e^{2\beta S_\gamma}$. These two events are disjoint, proving \eqref{eq:interior}.
\end{proof}

We use three further geometric facts. For a simple polygon of length greater than four, at most
three edges incident to a primal vertex are crossed. Adjacent crossed edges occur consecutively
along the polygon; three crossed edges form a consecutive U-shaped path. The graph $H_\gamma$
contains no four-cycle or six-cycle. A primal four-cycle of crossed edges would give degree four at
its central dual vertex. A primal six-cycle is the boundary of a $1\times2$ rectangle; since
$H_\gamma$ is a cut, its middle chord would also be crossed, giving a forbidden four-cycle. Thus
every cycle in any subgraph of $H_\gamma$ is even and has length at least eight. (This last fact
served the degree-factor bound of the earlier version of the argument described in
Section~\ref{sec:prior}; the arm family below uses only the first two.)

\section{Local flip families and contour weights}\label{sec:local}

All statements below concern simple polygons of length greater than ten. Lemma~\ref{lem:A} is
stated for lengths at least sixteen, and the eventual finite-memory estimate uses only lengths at
least eighteen.

Four separately valid upper bounds on $\mu(E_\gamma)$ are combined: the interior flip
\eqref{eq:interior}, the arm-flip bound of Lemma~\ref{lem:A}, the cap bound, and the
strict-deformation bound of Lemma~\ref{lem:S}. Each comes from its own injective flip map, and
Section~\ref{sec:interp} interpolates them. The earlier version of the argument
(Section~\ref{sec:prior}) used, in place of Lemma~\ref{lem:A}, one shared flip sum over ordinary
sites with degree-dependent factors; that bound is not used here. The proofs of
Lemmas~\ref{lem:A} and~\ref{lem:S} are long. We state both in the form the certificate uses. The
proof of Lemma~\ref{lem:A} is sketched in Section~\ref{sec:lemmaA} and given in full in
Appendix~\ref{app:lemmaA}; Lemma~\ref{lem:S} is proved in Section~\ref{sec:lemmaS}.

\subsection{Contour sites and the arm family}\label{sec:arms}

Label the edges of $\gamma$ as $e_0,\ldots,e_{n-1}$, indices mod $n$, with vertices $v_k$ and
$e_k=v_kv_{k+1}$. A vertex $v_k$ is a turn if $e_{k-1},e_k$ are not collinear; for $n>4$ no three
consecutive vertices turn the same way. A pair of consecutive equal turns forms a \emph{U-site},
the primal site whose sides are the three edges $e_{k-1},e_k,e_{k+1}$. Every other turn is a
\emph{corner}, the primal site with sides $e_{k-1},e_k$ on the inside of the turn. The side, left
or right, of a corner or U-site is its turn direction. A corner is \emph{flippable} if both its
edges are positive. A U-site is flippable if exactly two of its three edges are positive, and
\emph{strong} if all three are. Let $B$ be the number of strong sites.

Let $N$ count four-edge, all-positive motifs with relative turns LSL or RSR, where S is straight
and L/R are left/right. A representative is E,N,N,W. Its two turn sites, the primal sites at the
insides of its two turns, are neighbors across an uncrossed edge: the dual of that edge would meet
the already occupied midpoint of the two-edge straight segment.

Corners and U-sites, the \emph{contour sites}, occur in cyclic order $c_1,\ldots,c_K$, $K\ge2$. The
\emph{segment} $r_i=(c_i,c_{i+1})$ consists of the collinear edges from the last edge of $c_i$, at
position $0$, to the first edge of $c_{i+1}$, at position $\ell-1\ge0$. Positions
$1,\ldots,\ell-2$ are interior. Every edge of $\gamma$ lies in exactly one segment, except the
middle edge, or tip, of a U-site. A segment is same-sided if its two contour sites have the same
side and opposite-sided otherwise; segments with $\ell=1$ are opposite-sided. By the geometric
facts of Section~\ref{sec:gauge}, a site at an interior position has only its segment edge and
possibly the opposite side crossed, so it is never a contour site.

An \emph{arm} belongs to an \emph{on}, flippable corner, never to a U-site. It is a set of at most
two consecutive sites on the corner's side of one of its segments, starting next to the corner,
and every segment edge it covers must be positive. Within a segment $(c,c')$ of length $\ell$:
\begin{itemize}
\item[\textbf{(R1)}] \emph{Same-sided, common side $s$.} The forward arm of $c$ covers the
$s$-sites at positions $1,\ldots,u$, and the back arm of $c'$ covers those at $w,\ldots,\ell-2$,
with $u\le2$, $\ell-1-w\le2$ and $u<w$. Touching pairs, $u+1=w$, are counted once, by the
representative with the smallest $u$. The other side is never armed.
\item[\textbf{(R2)}] \emph{Opposite-sided, $\ell\ge2$.} Let $a(s)$ and $b(s)$ count the
admissible arms of $c$ within positions $1,\ldots,\min(s,2)$ and of $c'$ within
$\max(s+1,\ell-3),\ldots,\ell-2$, including the empty arm; a flippable U-site counts one and an
unflippable site zero. The split point $s(r)\in\{0,\ldots,\ell-2\}$ is the smallest maximizer of
$(1+a(s))(1+b(s))$. The two arms are chosen independently within these ranges, each on its own
site's side.
\item[\textbf{(R3)}] \emph{Reach, $\ell=2$ only.} If the segment is opposite-sided with $\ell=2$,
$c$ is a flippable corner, the first edge of $c'$ is positive and $c'$ is off, then $c$ may
instead arm the single site at position $1$ on its side, the reach site.
\item[\textbf{(R4)}] \emph{$\ell=1$.} No arms; both sites may be on only if their shared edge is
negative.
\end{itemize}

A \emph{configuration} assigns on or off to each flippable contour site, strong sites being off,
and an admissible arm choice to every segment. Its flip set $X$ is the union of the on sites and
the arm sites. The split point depends only on the geometry and signs, so the family $\mathcal A$
of configurations is a deterministic function of $(\gamma,J)$. Let $S_r$ be the $2\times2$ matrix
whose $(i,j)$ entry counts the arm choices of segment $r$ when its first site has state $i$ and its
second site state $j$, with $0$ off and $1$ on; an unflippable site forces its row or column to
vanish. Segments interact only through shared site states, so
\begin{equation}\label{eq:trace}
|\mathcal A|=\operatorname{tr}(S_{r_1}S_{r_2}\cdots S_{r_K}),
\end{equation}
with $S_{00}=1$, $S_{10}=a\le3$, $S_{01}=b\le3$ and $S_{11}\le ab$ in every segment.

\paragraph{Orientation.} The split point, the reach, the window ratios below and the
Lemma~\ref{lem:S} count $N_S$ change when the labelling is reversed. Lemmas~\ref{lem:A}
and~\ref{lem:S} hold for either labelling, because their proofs use only a vertex labelling. Every
contour sum below uses one fixed labelling per polygon, the counterclockwise one.

\paragraph{Variable sites.} If $E_\gamma$ is nonempty, every flip set lies in the box. A contour
site supports two disagreement incidences, whereas a fixed exterior site has at most one neighbor
in a rectangular box. An arm or reach site $y$ lies on the straight row from its corner along the
segment, and the site $y'$ across its segment edge has the same coordinate along that direction.
If $y$ were outside the box, so would be $y'$, and the crossed edge $yy'$ would have both endpoints
fixed at $+1$, contradicting $E_\gamma\ne\varnothing$.

\subsection{Lemma A: arm flips at contour corners}\label{sec:lemmaA}

\paragraph{Window ratio.} Fix the window length $W=9$. Each contour site $c$ receives a ratio
$\rho_c\ge1$ computed from the nine consecutive signed edges of $\gamma$ in which the first turn of
$c$ is window turn $W-2=7$; the second turn of a U-site is then also visible. Let
$c_0,\ldots,c_j=c$ be the contour sites visible in that window, oldest first. Let $P$ be the
product of the segment matrices between consecutive visible sites, except the last, and let $S$ be
the matrix of the segment into $c$.
\begin{itemize}
\item If $j\ge1$, $\rho_c$ is the minimum of $|uPS|_1/|uP|_1$ over the extreme rays
$u\in\{(1,0),(1,A_b)\}$, where $A_b=3$ if $c_0$ is a corner and $A_b=1$ if it is a U-site. The ray
$(1,A_b)$ is dropped if $c_0$ is of known type and unflippable; a strong site counts as
unflippable.
\item If $c_0$ is a corner at the first window turn, it may be the second half of an invisible
U-site. Both types are then tried, each treated as flippable with both rays kept, whatever the
signs of its visible edges, and $\rho_c$ is the minimum over the four (type, ray) pairs.
\item If $j=0$, the segment into $c$ has $\ell\ge7$, arms from its two ends cannot meet, and
$\rho_c=1+b$ with $b=S_{01}$.
\end{itemize}
Thus $\rho_c$ is a function of the signed window alone.

\begin{lemmaletter}{A}\label{lem:A}
Let $\gamma$ be a simple dual polygon of length $n\ge16$ in a rectangular plus-boundary box of the
transformed model, with either labelling and $\rho_c$ computed in that labelling, and let
$\beta\ge1$. With $\theta=1/4096$,
\begin{equation}\label{eq:lemmaA}
\mu(E_\gamma)\le 24\prod_{c}\rho_c^{-1}
\bigl[\sqrt{32}\,e^{-2\beta(1-6\theta)}\bigr]^{B}e^{-4\beta\theta N},
\end{equation}
the product running over all contour sites.
\end{lemmaletter}

\begin{proof}[Sketch of proof]
The complete proof is given in Appendix~\ref{app:lemmaA}; we sketch its steps here.

\emph{Energy.} For finite $P$ and $\sigma\in E_\gamma$, each positive crossed edge of $\partial P$
contributes $-2$ to $H(\sigma^P)-H(\sigma)$, and every other boundary edge at most $+2$. The change
is therefore at most $-4G(P)$, where $G(P)=g(P)-|\partial P|/2$ and $g(P)$ counts the positive
crossed boundary edges. A flip-set site is covered via specific edges, its tokens: an on corner
via both edges, an on U-site via its positive edges, and an arm site via its segment edge. The
rules imply that no edge is a token of both endpoints, that every positive crossed side of an on
contour site is a token, and that an arm site has at most two crossed sides and uncrossed lateral
sides. Each arm site's tether, the lattice edge to its predecessor toward the corner, is a distinct
uncrossed internal edge of $X$. Charging every internal positive crossed edge to an arm-site
endpoint of which it is not a token gives $G(X)\ge0$. Call $y\in X$ ambiguous if two
configurations with flip set $X$ cover it via different edges. Under the charging rule of
Appendix~\ref{app:A1}, ambiguous sites receive no charge. The edge between the two turn sites of an LSL/RSR motif with
both turn sites in $X$ is a further uncrossed internal edge that is not a tether, and distinct
motifs give distinct edges when $n>6$. Hence, for $n>6$,
\begin{equation}\label{eq:G}
G(X)\ge\#\mathrm{amb}(X)+L(X),
\end{equation}
where $L(X)$ counts such motifs. For $n=6$ the two motifs of a $1\times2$ rectangle share their
edge and \eqref{eq:G} fails.

\emph{Injectivity.} For $\sigma,\sigma'\in E_\gamma$, $\sigma^X=\sigma'^{X'}$ holds exactly when
$X\triangle X'$ is a union of connected components of $H_\gamma$ and
$\sigma'=\sigma^{X\triangle X'}$. A straight-line traversal shows that such a difference contains
no interior arm site. A reach site is not an interior contact, and the site across the last edge of
a contour site is never a reach site. Following these sites around $\gamma$ would force every
segment to have $\ell=1$, and an argument using the U-site tips and a net-turning count excludes
that case. So distinct flip sets have distinct images. Contour-site states are determined by $X$,
and the number of configurations with flip set $X$ is at most
$4^{\#\mathrm{amb}(X)}\le e^{4\beta G(X)}$ for $\beta\ge(\ln4)/4$. The injection bound and
\eqref{eq:G} therefore give
\[
\mu(E_\gamma)\le\Bigl[\sum_X e^{4\beta G(X)}\Bigr]^{-1}
\le2\Bigl[\sum_{\delta\in\mathcal A}e^{4\beta L(X(\delta))}\Bigr]^{-1}.
\]
The factor $2$ is an allowance for staircase polygons, all of whose segments have $\ell=1$; this
exception is in fact vacuous, but the constant $24=2\cdot12$ in \eqref{eq:lemmaA} keeps it.

\emph{Counting.} Since $S_{11}\le S_{10}S_{01}$, every nonnegative row vector $u$ satisfies
$(uS)_1\le S_{01}(uS)_0$, so the image lies in a cone determined by the next site. Telescoping a
Perron vector of $M=S_{r_1}\cdots S_{r_K}$ through these cones, and minimizing each
linear-fractional step ratio at an extreme ray, gives $\lambda\ge\prod_c\rho_c$ for the Perron root
$\lambda$. The entrywise bounds $M_{1j}\le3M_{0j}$ and $M_{i1}\le3M_{i0}$ give
$\lambda\le12M_{00}\le12\operatorname{tr}M$. With \eqref{eq:trace},
\begin{equation}\label{eq:count}
|\mathcal A|\ge\lambda/12\ge\prod_c\rho_c/12.
\end{equation}
The rule for an uncertain oldest corner is valid: if that corner is truly unflippable, only row
$0$ of the first segment matrix enters, and the flippable-U trial on the ray $(1,0)$ reproduces it.
An exhaustive exact check over the $513{,}024$ affected window and sign cases found the
implemented ratio never above the known-type window bound; this check confirms the hand argument
of Appendix~\ref{app:A3} and is not used in the proof.

\emph{Strong sites and motifs.} Let $T$ be the larger checkerboard class of strong sites,
$k=|T|\ge B/2$, and let $\mathcal A_T$ be the configurations in which no edge of a $T$-site is a
token. Flipping $T$ together with a flip set of $\mathcal A_T$ changes the energy by at most
$-4k-4G_T(X)$, with $G_T(X)\ge\#\mathrm{amb}_T(X)+L(X)$. Dropping the reach toward each site of $T$
and turning off its $\ell=1$ neighbors, together with their arms, maps $\mathcal A$ into
$\mathcal A_T$ with fibres of size at most $32$ (a finer count gives $16$). Hence
$|\mathcal A_T|\ge32^{-k}|\mathcal A|$. Forcing both turn sites of an LSL/RSR motif on, and
repairing one segment on each side, has fibres of size at most $2^4\cdot16^2=4096$. Each motif with
neither turn site strong nor an $\ell=1$ neighbor of $T$ is therefore occupied with uniform
probability at least $\theta=1/4096$ in $\mathcal A_T$, and for $n>6$ at least $N-B-4k$ motifs
qualify. Jensen's inequality then gives
\[
\mu(E_\gamma)\le\frac{2e^{-4\beta k}\,32^k\,e^{-4\beta\theta(N-B-4k)}}{|\mathcal A|}.
\]
With \eqref{eq:count}, $k\ge B/2$, and $32e^{-4\beta(1-4\theta)}\le1$ for $\beta\ge1$, this is
\eqref{eq:lemmaA}.
\end{proof}

The constants $24$ and $32$ could be $12$ and $16$: $24$ multiplies only a summable majorant and
$32$ is absorbed into $h$; the certificate keeps $24$ and $32$. Parts of the argument hold more
generally: the energy bound without the $L(X)$ term, injectivity, the strong-site deletion and
\eqref{eq:trace} for $n>4$; the $L(X)$ term and the motif count for $n>6$; the window ratio for
$n>W$. Lemma~\ref{lem:A} is used below only for $n\ge18$.

\subsection{Three- and four-site caps}\label{sec:caps}

Let $N_{\rm cap}$ count all-positive five-edge motifs LSSL/RSSR and six-edge motifs LSSSL/RSSSR. A
cap of the form E,$\mathrm N^k$,W, $k=3,4$, crosses $k+2$ boundary edges of a straight $k$-site
primal row. The row has $2k+2$ boundary edges, so flipping it changes energy by at most
\[
2[(2k+2)-2(k+2)]=-4.
\]
Both endpoints support two disagreement incidences and are variable; rectangular convexity makes
the intermediate sites variable as well. For a given support there are two possible cap routes.
Having both would force a polygon of length $2k+2\le10$. Different lengths cannot share the same
anchor and orientation, because the shorter closing edge would give degree three on the longer
route.

Color a vertical support with lower endpoint $(x,y)$ by $4x+y\pmod8$, and a horizontal support
with left endpoint $(x,y)$ by $x+4y\pmod8$, using separate palettes. These sixteen colors work for
both lengths. For vertical supports of one color, horizontal separation zero forces vertical
separation at least eight; horizontal separation one forces vertical separation at least four;
larger horizontal separation already prevents adjacency. Thus supports of one color are disjoint
and nonadjacent. The horizontal case is identical.

Choose a color containing $M\ge N_{\rm cap}/16$ supports. Every subset can be flipped, gaining at
least four energy units per support. The map from a source and a subset to the image is injective:
a crossed boundary edge of each support joins it to a site outside all selected supports, and its
image spin product recovers that support's flip bit. Consequently
\begin{equation}\label{eq:cap}
\mu(E_\gamma)\le(1+e^{4\beta})^{-M}
\le e^{-\beta N_{\rm cap}/4}.
\end{equation}

\subsection{Lemma S: strict local deformations}\label{sec:lemmaS}

A sub-path $\pi=(e_s,\ldots,e_{s+L-1})$ of $\gamma$, with $1\le L\le n-1$, runs between the dual
vertices $v_s$ and $v_{s+L}$. Put $d=|v_s-v_{s+L}|_1$, and let $n_-$ be the number of negative
bonds on $\pi$. The sub-path is \emph{strict} if $L-d>2n_-$. For an $L^1$ geodesic $\varrho$ from
$v_{s+L}$ to $v_s$, a monotone dual path with $d$ edges, every dual vertex has even degree in
$\pi\triangle\varrho$. The \emph{support} $P(\pi,\varrho)$ is the unique finite set of primal sites
whose coboundary is $\pi\triangle\varrho$: the sites enclosed with odd parity by $\pi$ followed by
$\varrho$. An index $i$ is an \emph{occurrence} if some sub-path $(e_{i-L+1},\ldots,e_i)$ with
$L\le W$ is strict, and $N_S$ is the number of occurrences. An all-positive U-site ($L=3$, $d=1$),
LSL/RSR motif ($L=4$, $d=2$) or cap ($L=5,6$) is strict; strict sub-paths may also contain
negative bonds.

\begin{lemmaletter}{S}\label{lem:S}
Let $3\le W\le n-1$, let $\gamma$ be a simple dual polygon of length $n\ge W+1$ in a rectangular
plus-boundary box of the transformed model, with either labelling, and let $\beta>0$.
\begin{itemize}
\item[\textup{(a)}] For every strict $\pi$ and geodesic $\varrho$, the support $P$ is nonempty. If
$P$ lies in the box, every $\sigma\in E_\gamma$ satisfies
\begin{equation}\label{eq:strict}
H(\sigma^P)-H(\sigma)\le2(d-L+2n_-)\le-4.
\end{equation}
\item[\textup{(b)}] With $K_W=2(W-1)^2$,
\begin{equation}\label{eq:lemmaS}
\mu(E_\gamma)\le(1+e^{4\beta})^{-\lceil N_S/K_W\rceil}\le e^{-4\beta N_S/K_W}.
\end{equation}
\item[\textup{(c)}] If $E_\gamma\ne\varnothing$, every support lies in the box.
\item[\textup{(d)}] $N_S$ does not decrease when a negative bond of $\gamma$ becomes positive.
\end{itemize}
\end{lemmaletter}

\begin{proof}
(a) Every lattice path between two dual vertices has length congruent to $d$ modulo two, so
$L-d-2n_-$ is even and at least $2$; also $d\ge1$, since $L\le n-1$ and $\gamma$ is simple. Let
$k=|\pi\cap\varrho|\le d<L$. Then $\pi\triangle\varrho\ne\varnothing$, so $P\ne\varnothing$ and
$\partial P=(\pi\setminus\varrho)\sqcup(\varrho\setminus\pi)$. On $E_\gamma$, an edge of
$\pi\setminus\varrho$ is crossed and contributes $-2J_e$; an edge of $\varrho\setminus\pi$
contributes at most $+2$, whether or not it belongs to $\gamma$. Since $\sum_{\pi}J_e=L-2n_-$ and
$\sum_{\pi\cap\varrho}J_e\le k$,
\[
H(\sigma^P)-H(\sigma)\le-2(L-2n_--k)+2(d-k)=2(d-L+2n_-).
\]
The overlap $k$ cancels, so $\varrho$ may run along or cross any part of $\gamma$.

(c) If $E_\gamma\ne\varnothing$, no crossed edge has both endpoints outside the box. So $\gamma$
lies in the closed rectangle $R^*$ formed by the unit squares of box sites. The geodesic lies in
the bounding box of its endpoints, hence in $R^*$. A site outside the box has a straight ray to
infinity that misses $R^*$ and crosses no edge of $\pi\triangle\varrho$, so it has parity zero and
is not in $P$.

(b) For each occurrence $i$, take the least strict length $L_i\le W$ ending at $e_i$, the
horizontal-first geodesic, its support $P_i$, and the anchor $v_{i+1}$; anchors are distinct.
Every $y\in P_i$ satisfies $|y-v_{i+1}|_1\le L_i-2$. Colour $i$ by the coset of $v_{i+1}$ modulo
$\Gamma_q=\{(q(m+l),q(m-l)):m,l\in\Z\}$, $q=W-1$, a sublattice of index $2q^2=K_W$ and minimum
$L^1$ norm $2q$. Two supports of one colour are then at $L^1$ distance at least
$(2W-2)-(L_i-2)-(L_j-2)\ge2$, so they are disjoint and no lattice edge joins them. By (a) and (c),
flipping any subset $I$ of one colour class changes the energy additively, by at most $-4|I|$.
Each support contains an endpoint of a positive crossed edge of $\pi_i\setminus\varrho_i$ whose
other endpoint lies outside every support of that colour; its image spin product recovers whether
$i\in I$. The map $(\sigma,I)\mapsto\sigma^{P_I}$ is therefore injective, and the largest colour
class, of size at least $\lceil N_S/K_W\rceil$, gives \eqref{eq:lemmaS}.

(d) Changing a negative bond to positive lowers $n_-$ on every sub-path containing it, so strict
sub-paths stay strict.
\end{proof}

\subsection{Interpolation, rounding and monotonicity}\label{sec:interp}

Let $x=e^{-t}\in(e^{-2},1)$, $c=1-t/(2\beta)$, $\delta=10^{-4}$, $\delta_S=6\cdot10^{-4}$ and
$c'=c(1-\delta-\delta_S)$. Take $W=9$, so $K_W=128$. A weighted geometric mean of valid upper
bounds is a valid upper bound. Raising \eqref{eq:interior}, \eqref{eq:lemmaA}, \eqref{eq:cap} and
\eqref{eq:lemmaS} to the exponents $1-c$, $c'$, $c\delta$ and $c\delta_S$, which sum to one, gives
\begin{equation}\label{eq:interp}
\mu(E_\gamma)\le x^{S_\gamma}\,24^{c'}\prod_c\rho_c^{-c'}
\bigl[\sqrt{32}\,e^{-2\beta(1-6\theta)}\bigr]^{c'B}
e^{-4\beta\theta c'N}\,e^{-\beta c\delta N_{\rm cap}/4}\,e^{-4\beta c\delta_SN_S/K_W}
\end{equation}
for every $\beta\ge1$, $0<t\le2\beta$, and simple $\gamma$ with $n\ge16$. No joint flip family is
needed. A strong site, motif or cap is also a Lemma~\ref{lem:S} occurrence, but it is penalized in
several bounds with total exponent at most one, so no single injection spends the same energy
twice.

Now fix
\begin{equation}\label{eq:params}
x=\frac{2796}{10000},\quad \beta_0=10^6,\quad c_r=1-701\cdot10^{-6},\quad
h=10^{-40},\quad z=z_{\rm cap}=z_S=10^{-8}.
\end{equation}
Then $t\approx1.274395<2$, because $7x>1$ and $e^2>7$. Since $t<2$, we have $c\ge1-1/\beta$ and
$\beta c\ge\beta-1$. Each condition below is monotone in $\beta$, so it suffices to check it at
$\beta_0$:
\begin{itemize}
\item $c'\ge(1-10^{-6})(1-7\cdot10^{-4})=0.9992990007\ge c_r$. Since $\rho_c\ge1$, this gives
$\rho_c^{-c'}\le\rho_c^{-c_r}\le\hat\rho_c$ for the rational window factors $\hat\rho_c$ of
Section~\ref{sec:state}. Also $24^{c'}\le24$.
\item $\beta c\delta\ge99.9999\ge96$ and $e^{-24}<10^{-8}$, so the cap factor is at most
$z_{\rm cap}^{N_{\rm cap}}$.
\item $4\beta c\delta_S/K_W\ge2999997/160000\approx18.749981>\ln10^8\approx18.420681$, so the
Lemma~\ref{lem:S} factor is at most $z_S^{N_S}$.
\item $2\beta c'(1-6\theta)\ge100$, $\sqrt{32}^{\,c'}<6$ and $6e^{-100}<10^{-40}$, so the strong
factor is at most $h^B$. Also $4\beta\theta c'\ge100$ and $e^{-100}<10^{-8}$, so the motif factor
is at most $z^N$.
\end{itemize}
Therefore, for $\beta\ge10^6$ and every simple $\gamma$ with $n\ge16$, in the counterclockwise
labelling,
\begin{equation}\label{eq:WA}
\boxed{\ \mu(E_\gamma)\le24\,W^A_\gamma(J),\qquad
W^A_\gamma(J):=x^{S_\gamma}\prod_c\hat\rho_c\;h^Bz^Nz_{\rm cap}^{N_{\rm cap}}z_S^{N_S}.\ }
\end{equation}

We will use $A_\gamma(J)=\min\{f_\beta(S_\gamma),24W^A_\gamma(J)\}$ for long contours. Two margins
are thin. The first condition holds only for $\beta_0\ge999{,}300$, with
$c'-c_r\ge7\cdot10^{-10}$ at $\beta_0=10^6$. The Lemma~\ref{lem:S} condition holds only while
$K_W\le130.29$. A smaller $\beta_0$, a larger $\delta$ or $\delta_S$, or a coarser colouring would
need a new factor table.

Crucially, $W^A_\gamma$ decreases when a negative crossed bond is changed to positive, with a
uniform ratio: for every $J$, every edge $e$ of $\gamma$ and either labelling,
\begin{equation}\label{eq:R}
\frac{W^A_\gamma(J_e=-1)}{W^A_\gamma(J_e=+1)}\ge r_{\min}x^{-2}\ge R:=\frac{21}{25}x^{-2}
=\frac{1750000}{162867}\approx10.745.
\end{equation}
The tilt contributes exactly $x^{-2}$. A sign change alters only the $W$ window factors whose
window contains $e$. An exact min-product dynamic program over all runs of nine consecutive,
geometrically consistent signed windows, each simple but not required to be globally
self-avoiding, bounds the product of their ratios for the full step factor, including $h$, $z$,
$z_{\rm cap}$ and $z_S$, on the certificate's rational table:
\[
r_{\min}=\frac{150199659974067527684884603713808432267638333}
{178787273959730501343076863514360728160672360}\approx0.8401026\ge\frac{21}{25}.
\]
The strong factor matters here. A positive sign can make a flippable U-site strong, which removes
its on-state from the arm count and can raise its window factor; only $h$ compensates, and with
$h=1$ the minimum is $1/4$ for the unrounded window factors (about $0.25024$ on the certificate's
rounded table). This constant is an exact finite computation, not a hand proof. Two separately
written programs computed the same rational at memory 13, the memory of the earlier certificate
with Lemmas A and S in Section~\ref{sec:prior}. Two further separately written programs reproduced the value in
floating point, and one of them also evaluated it exactly along the minimizing path. The generator
recomputed it at memory 15 on the byte-identical window table, which does not depend on the memory.
Since $R>4$, the weight is strictly decreasing in each sign, and the star comparison below applies.

\section{Exact star law and its comparison}\label{sec:star}

Put $r=1-p$. For a specified transformed black-star sign pattern, its probability is $p^4+r^4$ if
it has zero negatives, $p^3r+pr^3$ if it has one specified negative, and $p^2r^2$ if it has two
specified negatives. Patterns with three or four negatives have probability zero. Thus, for
distinct negative indicators $Y_i$ within a star,
\begin{equation}\label{eq:moments}
\E Y_i=a=r-2r^3+r^4=pr(1+pr),\qquad
\E Y_iY_j=b=(pr)^2\le a^2,
\qquad \E Y_iY_jY_k=0.
\end{equation}

A simple polygon visits a black star in a consecutive run of one, two, or three edges, or in two
opposite, separated edges. For an opposite pair, replace its joint law by independent Bernoulli
variables of mean $a$. Conditional on all other stars, let $F$ be the weight as a function of this
pair. By \eqref{eq:R},
\[
\Delta_{12}F=F(1,1)-F(1,0)-F(0,1)+F(0,0)
\ge F(1,1)(1-2/R)>0.
\]
The replacement increases the expectation by $(a^2-b)\Delta_{12}F$. Doing it independently for
each opposite pair leaves a product law over consecutive runs, retaining exact correlations within
each run. It dominates $\E W^A_\gamma(J')$.

For a specified sign pattern on $k$ selected star edges, containing $l$ negatives, write its
probability as $P_k(l)$. These are probabilities of individual patterns, not probabilities of the
negative count:
\begin{equation}\label{eq:Pk}
\begin{array}{c|rrrr}
k\backslash l&0&1&2&3\\\hline
1&1-a&a&&\\
2&1-2a+b&a-b&b&\\
3&1-3a+3b&a-2b&b&0
\end{array}
\end{equation}
The first edge of a run uses probability $a$ for a negative sign. After $k$ edges with $l$
negatives, use $P_{k+1}(l+1)/P_k(l)$ for a negative extension, and $P_{k+1}(l)/P_k(l)$ for a
positive extension. Since a polygon longer than four has a run boundary, multiplying these factors
cyclically telescopes to exactly the product run law, even when the selected root splits a run.

\begin{lemma}[endpoint extension and positive patches]\label{lem:endpoint}
An upper bound for the product-run expectation at $p_0$ bounds $\E W^A_\gamma(J')$ for every
$p\ge p_0$. The same bound holds after any finite collection of complete original black stars is
forced to be entirely positive.
\end{lemma}

\begin{proof}
On $0\le r\le1-p_0$, both $a(r)$ and $b(r)$ increase with $r$. On a run of at most three
indicators, expand the weight as a multilinear polynomial. Its nonconstant coefficients are
nonnegative by \eqref{eq:R}. For two variables the preceding mixed-difference bound suffices; for
three, dropping the positive two-variable terms bounds the coefficient below by
\[
F(1,1,1)(1-3/R-1/R^3)>0.
\]
Compare moments one run at a time: singleton moments are $a$, pair moments $b$, and triple moments
zero. This proves the endpoint comparison. It does not require monotonicity of the conditional
probabilities in \eqref{eq:Pk}. A forced original positive star becomes deterministically positive
after the gauge transformation. Its substitution decreases $W^A_\gamma$ pointwise; other stars keep
their independent laws. Apply the same comparisons to those remaining stars. The case $p=1$ also
follows directly.
\end{proof}

At the certified endpoint $r_0=463/10000$ the moments are exactly
\begin{equation}\label{eq:ab}
a=\frac{461060897128161}{10^{16}},\qquad
b=\frac{19497797128161}{10^{16}}.
\end{equation}

\section{The finite-memory certificate}\label{sec:cert}

We describe the finite object whose exact verification supplies contour summability.
Finite-memory self-avoiding-walk automata are an established method~\cite{PT2000,Couronne2025};
the signs, local window factors, and star conditionals are the present decoration of that method.

\subsection{State space and local charging}\label{sec:state}

Retain fifteen consecutive dual edges, up to translation and rotation, normalizing the first edge to
point east. Encode the remaining edges by fourteen turns in $\{\mathrm S,\mathrm L,\mathrm R\}$.
Retain exactly the histories having no repeated vertex. To extend a history, append a
nonbacktracking edge, reject it if its new endpoint is any remembered vertex, then discard the
oldest edge and renormalize. There are $1{,}604{,}149$ geometric histories, one quarter of the
number of fifteen-step self-avoiding walks, and $4{,}311{,}333$ geometric extensions.

Appending the edge $e_i$ multiplies by a step factor of the nine-edge window
$e_{i-8},\ldots,e_i$, determined by its turns and signs. The step factor is the product of:
\begin{itemize}
\item $\hat\rho_c$, if a contour site $c$ is typed at this step, meaning that its first turn is
window turn $7$ and is not the second turn of a U-site;
\item $h$, if that site is strong;
\item $z$, if the newest four edges form an all-positive LSL/RSR motif;
\item $z_{\rm cap}$, if the newest five or six edges form an all-positive LSSL/RSSR or LSSSL/RSSSR
cap;
\item $z_S$, if some sub-path of length at most nine ending at $e_i$ is strict.
\end{itemize}
The segment matrices inside each window ratio follow (R1)--(R4) exactly: the split point is the
smallest maximizer of $(1+a(s))(1+b(s))$, reach applies only at $\ell=2$ with the end site off,
same-sided touching pairs count once, and the $\ell=1$ pair of on sites with a negative shared edge
is allowed. Around a cyclic path each contour site is typed exactly once and each index is newest exactly once,
so the step factors multiply to $\prod_c\hat\rho_c\,h^Bz^Nz_{\rm cap}^{N_{\rm cap}}z_S^{N_S}$ in
the traversal orientation. The family $\mathcal A$, and hence every $\rho_c$, depends only on the
cyclic signed turn sequence. Remote contacts of the polygon enter only the energy and injectivity
steps of Lemma~\ref{lem:A}, which allow arbitrary contacts. So the window determines the factor
exactly. The window needs $W-1=8$ remembered past edges, and fifteen are retained.

The factor table has $4{,}067$ simple nine-edge windows and $2{,}082{,}304$ window and sign cases;
$1{,}075{,}200$ of them type a site, and $44{,}288$ type a strong U-site. They give $77$ distinct
ratios $\rho$, all in $[1,11/2]$ with denominators at most $47$. The rational factor is
\[
\hat\rho=\bigl\lceil10^{15}\rho^{-1}/(1-\varepsilon\Lambda(\rho))\bigr\rceil/10^{15},
\qquad\varepsilon=701\cdot10^{-6},
\]
where $\Lambda(\rho)\ge\ln\rho$ is the artanh series for $\ln\rho$, with $80$ terms and a
geometric tail bound. Since $e^y\le(1-y)^{-1}$ for $0\le y<1$, $\hat\rho\ge\rho^{-c_r}$.
Exact-fraction and 80-digit decimal checks confirm this for all $77$ values, with relative excess
at most $7.146\cdot10^{-7}$.

Initially retain the eight preceding signs, with bit zero the newest. Each nine-edge window
supplies its step factor, and the newest two signs select the star conditional. Compress the sign
history by retaining every bit needed for an outgoing factor or a successor's retained bits, and
always retaining the newest two bits for star conditionals. Precisely, for a geometric transition
$i\to j$, close the masks under $D_i\leftarrow D_i\cup(D_j\gg1)$, where $\gg1$ is a one-bit right
shift: successor bit $k\ge1$ comes from current bit $k-1$, while successor bit zero is the new
sign. The closure converges in five rounds. This is exact state identification: forgotten bits
affect neither current nor future factors.

The geometric mask counts are
\begin{center}
\begin{tabular}{l|rrrrrr}
Mask (decimal) & 3 & 15 & 31 & 63 & 127 & 255\\\hline
Geometric histories & 11{,}482 & 9{,}589 & 134{,}568 & 433{,}200 & 511{,}976 & 503{,}334
\end{tabular}
\end{center}
Enumerating all assignments to the retained bits gives $226{,}616{,}760$ states. Double this by a
bit specifying whether the black primal endpoint is on the left of the current directed dual edge.
A straight extension toggles this bit; a turn preserves it. A left turn continues the current black
star exactly when black is on the left, and similarly for a right turn. The preceding turn and
newest two signs determine which conditional in \eqref{eq:Pk} is needed. A fourth edge around the
same star would close a unit dual square and is rejected by the remembered-vertex condition.

\subsection{Matrix entries and polygon comparison}\label{sec:matrix}

Let $M$ be the nonnegative rational matrix on the resulting $453{,}233{,}520$ states. A labeled
extension contributes its conditional sign probability from \eqref{eq:Pk}, a tilt $x$ for a
positive new bond or $x^{-1}$ for a negative one, and its step factor. Sum the contributions when
several labeled extensions have the same ordered pair of states. There are $2{,}444{,}083{,}264$
labeled transitions. The exact enumeration and rational arithmetic are specified by the generator
program, whose exact verify mode checks the witness, and separately reconstructed in a separately
written verifier (Appendix~\ref{app:cert}).

Every simple signed polygon of length $n\ge18$, with a selected directed root and absolute
location, defines a cyclic labeled path of this matrix; a cyclic history is allowed exactly when
$n\ge17$, and polygon lengths are even. Its product equals $W^A_\gamma$ in its traversal orientation
times its probability under the product run law: every bond tilt, window factor, and conditional
probability appears exactly once. The memory condition accepts the path because the polygon is
simple and longer than the remembered window. Conversely, normalized turns and extension labels
recover the rooted polygon and its signs up to translation and rotation; compression does not erase
extension labels. The location and initial-direction factors below account for those remaining
choices. Expansion of the trace counts these labeled paths even when matrix entries aggregate
parallel transitions. Other trace terms, including geometrically nonclosing paths, are nonnegative
and harmless.

\begin{certificate}\label{cert:main}
The positive integer vector $v$ of Appendix~\ref{app:cert} satisfies
\begin{equation}\label{eq:cert}
Mv\le\frac{9999}{10000}v
\end{equation}
in every row. Both verifiers give the exact maximum row ratio
\begin{equation}\label{eq:maxratio}
\max_i\frac{(Mv)_i}{v_i}
=\frac{171018529541785850196295426805902728222017449}
{171199006045528850117427200000000000000000000}
<\frac{9999}{10000}.
\end{equation}
\end{certificate}

Its value is $0.998945808694\ldots$, a relative slack of $9.543\cdot10^{-4}$ below the bound.
Acceptance uses integer arithmetic, with no floating-point tolerance. The witness was found
numerically; its discovery procedure is not an assumption in verification.
Appendix~\ref{app:cert} describes the certificate data, its verification, and the status of each
ingredient.

Let $D_v$ be diagonal with entries $v_i$. The row sums of $D_v^{-1}MD_v$ are at most $q=0.9999$.
Those of its $n$-th power are at most $q^n$, so
\[
\operatorname{tr}M^n\le453{,}233{,}520\,q^n.
\]
A polygon of length $n$ surrounding a fixed site has root coordinates within a box of at most
$(2n+2)^2$ lattice locations. Map each polygon to its counterclockwise closed walk from a canonical
root, with one of four initial directions; this injects the polygons into the rooted cyclic paths
counted by the trace. Lemma~\ref{lem:endpoint} and the trace estimate give
\begin{equation}\label{eq:majorant}
\sum_{\substack{|\gamma|=n\\0\in\operatorname{int}\gamma}}
\E\,24W^A_\gamma(J')
\le24\cdot4(2n+2)^2\,453{,}233{,}520\,(0.9999)^n,
\qquad n\ge18.
\end{equation}
The same bound holds under any favorable-patch conditioning in Lemma~\ref{lem:endpoint}. Its sum
over $n$ is finite. Lengths at most sixteen form a finite collection and require no matrix
estimate. Summability, rather than a small numerical value for the total in \eqref{eq:majorant},
is what the next step needs.

\section{A favorable finite patch produces mean overlap}\label{sec:patch}

Fix a site $x$. Let $G_R(x)$ be the event that all original bonds in a growing finite collection
of complete black stars near $x$ are positive. Choose the collections to exhaust the lattice as
$R\to\infty$. Their probability is $p^{4K_R}>0$, where $K_R$ is their number of stars. On this
event those transformed stars are positive; unconditioned stars remain independent with their
original transformed law.

For long contours, of length at least eighteen, use $A_\gamma=\min(f_\beta,24W^A_\gamma)$, with
$W^A_\gamma$ in the counterclockwise labelling. For the finitely many lengths at most sixteen use
$A_\gamma=f_\beta$. Lemma~\ref{lem:contour} and a union bound imply, for any box in which $x$ is
variable,
\begin{equation}\label{eq:union}
\E[\mu^+_{\Lambda,J'}(\sigma_x=-1)\mid G_R(x)]
\le\sum_{\gamma\ni x}\E[A_\gamma(J')\mid G_R(x)],
\end{equation}
where the sum is over surrounding simple polygons. Including contours incompatible with the box
only enlarges the bound. For a fixed polygon, all crossed bonds eventually lie in the
forced-positive patch, so its eventual contribution is at most
$f_\beta(|\gamma|)\le e^{-2\beta|\gamma|}$. Equation~\eqref{eq:majorant} supplies a summable bound
uniform in $R$ for the long lengths, and the short set is finite. The constant $24$ enters only
this dominating bound. Dominated convergence therefore gives
\begin{equation}\label{eq:limsup}
\limsup_{R\to\infty}\sum_{\gamma\ni x}
\E[A_\gamma(J')\mid G_R(x)]
\le\sum_{\gamma\ni x}e^{-2\beta|\gamma|}<\frac14.
\end{equation}
Here a crude elementary count is enough. At length $n$, at most $4(2n+2)^23^{n-1}$ rooted
nonbacktracking candidates surround $x$. Set $u=3e^{-2\beta}\le1/100$. The right side of
\eqref{eq:limsup} is bounded by
\[
\frac{16}{3}\sum_{n\ge4}(n+1)^2u^n
\le\frac{16}{3}\frac{25\cdot10^{-8}}{1-0.02}<\frac14.
\]
Thus some finite $R$ gives constants $d>0$ and $g=\Pp(G_R(x))>0$ for which
\begin{equation}\label{eq:magn}
\E[m'_{\Lambda,x}\mid G_R(x)]\ge d,
\quad m'_{\Lambda,x}=\mu^+_{\Lambda,J'}(\sigma_x),
\quad \E[(m'_{\Lambda,x})^2]\ge gd^2.
\end{equation}
The last inequality is conditional Jensen. The transformed law is invariant under translations
preserving checkerboard color. Make the construction for both colors, take a common finite radius,
and the smaller positive constant. This gives $c_0>0$ uniformly for sites a fixed distance inside
the boxes. That bulk has asymptotic density one.

Return through the gauge to $b=\eta$. Since squared magnetizations are invariant and replicas are
conditionally independent,
\[
\E\langle Q_\Lambda\rangle_{J,b,0}
=\frac1{|\Lambda|}\sum_{x\in\Lambda}\E[m_{\Lambda,J,x}^2].
\]
Equation~\eqref{eq:magn} gives the first inequality of \eqref{eq:overlap}. Jensen on the joint
disorder/replica probability space gives the second.

\section{Thermodynamic response and Gibbs nonuniqueness}\label{sec:response}

\subsection{Boundary independence and the response}\label{sec:boundary}

For free boundary, the quenched pressure in \eqref{eq:P} has a thermodynamic limit. One elementary
construction tiles a large rectangle by fixed-size boxes and deletes interactions across tile
boundaries. The change in the two-replica Hamiltonian is at most twice the number of deleted edges,
hence the pressure error per site is $O(\beta/\ell)$ for tile side $\ell$, plus a vanishing outer
remainder. Independence and translation invariance make the expected tiled log partition function
additive. Sending the large box to infinity and then $\ell\to\infty$ makes the upper and lower
limits agree. The on-site replica interaction creates no tile-boundary term.

For any prescribed boundary, including $b=\eta(J)$, comparison to free boundary gives
\begin{equation}\label{eq:bdry}
|P_\Lambda^b(\lambda)-P_\Lambda^{\rm free}(\lambda)|
\le2\beta\frac{|\partial E_\Lambda|}{|\Lambda|}\longrightarrow0.
\end{equation}
This is uniform in disorder and $\lambda$. For $\lambda>0$, the partition-function ratio and
Jensen give
\begin{equation}\label{eq:jensen}
\begin{aligned}
P_\Lambda^b(\lambda)-P_\Lambda^b(0)
&=\frac1{|\Lambda|}\E\log
\left\langle e^{\beta\lambda|\Lambda|Q_\Lambda}\right\rangle_{J,b,0}\\
&\ge\beta\lambda\,\E\langle Q_\Lambda\rangle_{J,b,0}.
\end{aligned}
\end{equation}
Passing to the limit proves $P(\lambda)-P(0)\ge\beta\lambda c_0$. Convexity ensures the right
derivative exists, and $P'_+(0)\ge\beta c_0$, proving $\qEA\ge c_0$. With free boundary, flipping
one entire replica changes $\lambda$ to $-\lambda$, so $P$ is even. Its derivative therefore has a
jump of at least $2\beta c_0$ at zero. This argument is the special case of the established
EA-response bridge~\cite{IMT2024} needed here.

\subsection{Infinite-volume states}\label{sec:gibbs}

Fix $p$ and a finite $\beta$ in \eqref{eq:hyp}. View each finite-volume measure, with its
prescribed exterior configuration, as a probability measure on the full spin space. The joint laws
of $(J,\mu^b_{\Lambda,J})$ have subsequential limits: both the disorder product space and the space
of spin probability measures are compact in their local topologies. For every finite region, once
it lies inside $\Lambda$, the measure satisfies its DLR conditional equations. The corresponding
finite-range kernels depend continuously on finitely many disorder and spin coordinates. The
limiting joint law is consequently supported on pairs $(J,\mu)$ with $\mu$ a Gibbs measure for $J$.

At a fixed site the function $\mu\mapsto\mu(\sigma_0)^2$ is continuous and bounded.
Equation~\eqref{eq:magn} passes to the joint limit, giving positive probability of a Gibbs measure
with nonzero one-point expectation. Its global spin flip is a different Gibbs measure for the same
disorder. The nonuniqueness event is measurable: for any compatible metric on spin probability
measures, the set of triples $(J,\mu,\nu)$ with both measures DLR and distance at least $1/k$ is
compact, its projection onto disorder space is compact, and nonuniqueness is the union of these
projections over positive integers $k$. The event is also translation invariant, and the original
iid disorder is ergodic. This positive-probability event therefore has probability one. The
assertion is for each fixed $\beta$; no common exceptional null set over an uncountable collection
of temperatures is needed. This completes Theorem~\ref{thm:main}.\qed

\section{Relation to prior work and scope of the contribution}\label{sec:prior}

Low-temperature ferromagnetism at sufficiently small antiferromagnetic concentration was
established by Avron--Roepstorff--Schulman~\cite{ARS1981}. The publisher abstract of
Horiguchi--Morita~\cite{HM1983} gives an explicit sufficient positive-bond fraction of
approximately $0.974$. Their full historical proofs were not available to us. In particular, their
stated observable is ferromagnetism, which is stronger than the present EA-order conclusion. A
smaller sufficient $p$ here is not a strict improvement of their full theorem.

The proof architecture is inherited: random Peierls estimates and favorable
events~\cite{Bovier2001}, multiple-image contour maps and Fibonacci control already used in
spin-glass work~\cite{GR2018}, and finite-memory automata~\cite{PT2000,Couronne2025}. The gauge
operation is standard; majority-based local gauge improvement also has prior
formulations~\cite{FIA2011}. The passage from selected-boundary overlap to a thermodynamic response
is established~\cite{IMT2024}.

The present construction supplies the particular arm-flip family with its split and reach rules,
the window-ratio lower bound on its size, the strict-deformation packing, compatible cap estimates,
correlated-star run comparison, and exact finite certificate. The literature check was made for the
earlier version of the construction, the one giving $p\ge0.9553$ described below, which used a
positive-crossed conflict graph with cycle-phase exclusion and degree factors in place of the arm
family and had no strict-deformation bound. That check did not locate an earlier statement of that
precise combination. The arm family and Lemma~\ref{lem:S} were not separately compared with the
literature. None of this is a priority proof. We describe these as model-specific refinements and a
computer-assisted application, with their historical priority unresolved.

Independent recent work of Tomar~\cite{Tomar2026} concerns decoding of the surface code. Its
Theorems~2.1--2.3 prove, without sampling, that every minimum-weight decoder of the planar and
rotated surface codes has threshold at least $0.0465$ under independent bit flips ($0.046$ on the
toric code), by counting labelled failure paths with finite-memory transfer matrices and an integer
potential. That is a zero-temperature decoding statement, whereas Theorem~\ref{thm:main} concerns
the Edwards--Anderson response and Gibbs nonuniqueness at fixed $\beta\ge10^6$; neither result
implies the other. The two certificates use closely related finite-memory path counting.

Earlier versions of this argument, not published, gave the following bounds; they are not proved
in this paper. The first gave $p\ge0.95953$ at $\beta\ge100$. The next, the earlier version
referred to above, gave $p\ge0.9553$ at $\beta\ge10^6$, with a memory-13 certificate of
$6{,}022{,}280$ rows. Later certificates at the same temperature gave $p\ge0.9550$ (memory 15,
$43{,}838{,}792$ rows), $0.9547$ (memory 13 with Lemma~S, $60{,}316{,}512$ rows), $0.9544$
(memory 15 with Lemma~S, $436{,}646{,}128$ rows) and $0.9539$ (memory 13 with Lemmas A and S,
$62{,}567{,}136$ rows), before the present $0.9537$. The first step increased the explicit
inverse-temperature requirement from $100$ to $10^6$. This is a quantitative tradeoff, not a
sharper result at every temperature, and for $100\le\beta<10^6$ the unpublished bound
$p\ge0.95953$ remains the one this line of argument gives. Neither bound settles ordering for
$p=1/2+\varepsilon$, nor does the argument settle a distinct spin-glass phase in two dimensions.
No Nishimori-line restriction is imposed in Theorem~\ref{thm:main}.

\appendix

\section{Elementary scalar checks}\label{app:scalars}

Two exact scalar checkers verify the sufficient inequalities of
Sections~\ref{sec:local}--\ref{sec:cert} at the certified parameters: one in BigInt integer
arithmetic ($38$ assertions) and a separately written one in exact fractions ($37$ checks).
Exponentials are bounded below by finite Taylor sums, and the remaining comparisons reduce to
integer arithmetic. These details isolate rounding from the finite matrix computation.

The checks cover:
\begin{itemize}
\item $7x>1$, so $x>1/7>e^{-2}$ and $t<2$;
\item $(1-1/\beta_0)(1-\delta-\delta_S)\ge c_r$;
\item $(\beta_0-1)\delta\ge96$ and $24^{16}>10^8\cdot16!$, for the cap factor;
\item $e^{X}\ge10^8$ at $X=4(\beta_0-1)\delta_S/K_W=2999997/160000$, for the Lemma~\ref{lem:S}
factor;
\item $2(\beta_0-1)(1-\delta-\delta_S)(1-6\theta)\ge100$, $32<36$ and
$100^{100}>6\cdot10^{40}\cdot100!$, for the strong factor;
\item $4(\beta_0-1)(1-\delta-\delta_S)\theta\ge100$ and $100^{100}>10^8\cdot100!$, for the motif
factor, and $32e^{-4(1-4\theta)}<1$;
\item $r_{\min}\ge21/25$, $R>4$, $1-2/R>0$ and $1-3/R-1/R^3>0$;
\item at $r_0=463/10000$: $1-6r_0^2>0$, $r_0<1/2$, $b\le a^2$, $a>2b$, $1-3a+3b>0$ and
$1-2a+b>0$, with the exact moments \eqref{eq:ab} printed by both checkers;
\item the colouring lattice $\Gamma_8$ has index $128$ and minimum $L^1$ norm $16$;
\item the matrix range: $18$ is the least even $n\ge m+2=17$ at memory $m=15$, and $18\ge16$,
$18\ge W+1$, $18>10$ and $m\ge W-1$.
\end{itemize}

A third check confirms $\hat\rho\ge\rho^{-c_r}$ for all $77$ window ratios in exact fractions and
80-digit decimals. Negative controls fail as intended: $x=1/2$, $x=14/100$, $r_{\min}=1/4$,
$r_{\min}=20999/25000$, and matrix threshold $16$ at memory $15$. All constants are rounded in the
direction that enlarges the contour majorant. The three checkers are part of the companion data
record described in Appendix~\ref{app:cert}.

\section{Reproducible certificate and verification record}\label{app:cert}

\paragraph{The certificate.} The finite computation verifies the inequality \eqref{eq:cert} for
the matrix $M$ of Section~\ref{sec:matrix} at $p_0=9537/10000$, $x=2796/10000$, memory $15$ and
window $W=9$, with the constants \eqref{eq:params} and the rational window factors $\hat\rho$ of
Section~\ref{sec:state}. The matrix has $453{,}233{,}520$ rows and $2{,}444{,}083{,}264$ labeled
transitions. The witness is the positive integer vector $v$ of Certificate~\ref{cert:main}, with
one entry per row in the row order defined by the generator; its entries run from $4508$ to
$2^{52}$. It is stored in the binary format PWITv001: the eight-byte identifier
\texttt{PWITv001}, the number of entries as an unsigned 64-bit little-endian integer, and then the
entries in the same encoding. The raw witness has $3{,}625{,}868{,}176$ bytes, with SHA-256
\begin{center}
\small\texttt{8830fb6ef7db23b26a06550c14d39b023c49ec53bf12d2e0256df8549ef4cee7}.
\end{center}
Its xz-compressed form has $106{,}848{,}080$ bytes, with SHA-256
\begin{center}
\small\texttt{cdf6e6efa8f9738f51e529be5af8ca1b2ae3c2d27f109c6a441154c89549d562},
\end{center}
and decompresses to the raw witness. The exact maximum row ratio is \eqref{eq:maxratio}.
\dataavailability

\paragraph{The two exact verifiers.} Both read the witness and check
$(Mv)_i\le\frac{9999}{10000}v_i$ for every row $i$ in integer arithmetic, with no floating-point
tolerance.
\begin{itemize}
\item \emph{The generator.} The program that enumerates the automaton of Section~\ref{sec:state}
and produced the witness has an exact verify mode. It rebuilds the geometric histories, the mask
closure, the window-factor table and the rational matrix entries of Section~\ref{sec:matrix} from
the parameters, and checks every row term. At the certified parameters it checked all
$2{,}444{,}083{,}264$ row terms, found no failing row, and reported the maximum ratio
\eqref{eq:maxratio}. Its exact check needs the Boost headers (version 1.83 was used).
\item \emph{The separately written verifier.} It builds its own geometric automaton and its own
list of window ratios, computes the exact coefficient table from $p_0$, $x$, $h$, $z$,
$z_{\rm cap}$, $z_S$ and that list in exact rational arithmetic, then streams the witness and
checks every row; a final reduction step compares the maximum ratio with \eqref{eq:maxratio} and
with the bound $9999/10000$. It derives the same $453{,}233{,}520$ rows and
$2{,}444{,}083{,}264$ labeled transitions, accepts all rows, and reports the same maximum ratio
\eqref{eq:maxratio}. It needs about 3.6~GB of memory.
\end{itemize}
Their independence is partial. The verifier was written for the memory-13 certificate from the
text of Lemma~\ref{lem:A}, independently of the generator's source, but it shares the definition
of $\hat\rho$ and the row conventions, and its geometry and star-class code descends from an earlier
separately written verifier. No new verifier was written for memory 15; that code path was
validated by an exact regression on the memory-15 Lemma~S witness (Section~\ref{sec:prior}) and by
a fresh trace test.

\paragraph{Negative controls and trace tests.} Both verifiers reject a bound just below the
maximum ratio, $998945808694/10^{12}$ ($49{,}592{,}382$ rows fail; the bound
$998945808695/10^{12}$ is accepted), $p=9536/10000$ with this witness ($239{,}775{,}642$ rows),
removal of the Lemma~\ref{lem:S} factor ($63{,}181{,}252$ rows) or of the window factors
($151{,}882{,}152$ rows), and single lowered witness entries. Zero, truncated and padded witnesses
are rejected. Random signed polygons walked through the automaton reproduce every window factor
and occurrence count, and every polygon with $n\le16$ is disallowed. The scalar controls are listed
in Appendix~\ref{app:scalars}.

\paragraph{Verification steps.} Schematically, the verification consists of three independent
runs.
\begin{enumerate}
\item \emph{Scalar checks.} Run the two scalar checkers of Appendix~\ref{app:scalars} with
$x=2796/10000$, $p_0=9537/10000$, the exact $r_{\min}$ of \eqref{eq:R}, $W=9$, memory $15$ and
least matrix length $18$, and run the $\hat\rho$ check on the list of the $77$ window ratios.
\item \emph{Separately written verifier.} Build the memory-15, $W=9$ automaton and write its list
of window ratios; compute the exact coefficient table from $p_0=9537/10000$, $x=2796/10000$,
$h=10^{-40}$, $z=z_{\rm cap}=z_S=10^{-8}$ and that list; stream the decompressed witness through
the verifier with the bound $9999/10000$; reduce the reported maximum ratio and compare it with
\eqref{eq:maxratio} and $9999/10000$.
\item \emph{Generator.} Run the generator's verify mode with memory $15$, $W=9$, $p=9537/10000$,
$x=2796/10000$ and bound $9999/10000$ on the witness.
\end{enumerate}
The recorded generator run read the raw witness file; a control run accepted the witness streamed
through a pipe. The three scalar checks and the separately written verifier were rerun on
29 September 2026: all passed, and the verifier accepted all $453{,}233{,}520$ rows with the ratio
\eqref{eq:maxratio} in about 100~s. The generator run was not repeated.

\paragraph{What the certificate must check.} A certificate for \eqref{eq:WA} and
Theorem~\ref{thm:main} must check four things: (i) exact rational window factors with
$\hat\rho\ge\rho^{-c_r}$, hence $\hat\rho\ge\rho^{-c'}$, for every window (Section~\ref{sec:state}
and the third check of Appendix~\ref{app:scalars}); (ii) the sign-monotonicity minimization of
Appendix~\ref{app:A5} on the rational table, with a minimum $r_{\min}$ such that
$r_{\min}x^{-2}\ge3.2$ (here $r_{\min}x^{-2}\ge R>4$ by \eqref{eq:R}); (iii) a positive vector $v$
with $Mv\le qv$ for some $q<1$ (Certificate~\ref{cert:main}); and (iv) an independent
reimplementation of the segment matrices, the window ratio and the split rule (the separately
written verifier builds its own list of window ratios).

\paragraph{Status of the ingredients.}
\begin{itemize}
\item \emph{Matrix inequality.} Two exact verifiers accept the witness with the identical ratio
\eqref{eq:maxratio}: the generator's verify mode and the separately written verifier, with the
partial independence described above.
\item \emph{The constant $r_{\min}$.} The ratio $r_{\min}$ of \eqref{eq:R} is an exact
computer-verified minimization (Appendix~\ref{app:A5}), not part of the hand proof of
Lemma~\ref{lem:A}. It is checked by the certificate programs: two separately written programs
computed it in exact rational arithmetic, and the generator recomputed it on the window table of
the present certificate (Section~\ref{sec:interp}).
\item \emph{Memory 15.} Relative to the memory-13 certificate with Lemmas A and S
(Section~\ref{sec:prior}), memory 15 changes only the automaton, the length threshold ($n\ge18$,
with $n=16$ moved to the short set), the endpoint $r_0$ and the tilt $x$ (from $2793/10000$ to
$2796/10000$).
\item \emph{Window convention.} The certificate and \eqref{eq:WA} use the rule of
Section~\ref{sec:lemmaA} for an uncertain oldest corner, whose validity is proved in
Appendix~\ref{app:A3}. A stricter reading, also valid, changes
some window ratios and gives a different matrix ($464{,}454{,}768$ rows at memory 15), to which this
witness does not apply.
\item \emph{Not done.} No spin-level or exact Gibbs test of \eqref{eq:lemmaA} with the implemented
window ratios, and no formalization in a proof assistant.
\item \emph{Minimality.} The value $0.9537$ is not claimed to be optimal on the $10^{-4}$ grid. At
$p=0.9536$ this witness fails, and floating-point power iteration puts the spectral radius near
$0.99996>0.9999$ at the scanned tilts; no rigorous lower bound was produced.
\end{itemize}

The computation proves the finite rational inequality \eqref{eq:cert} and the constant $r_{\min}$;
Sections~\ref{sec:gauge}--\ref{sec:response} establish why they imply the theorem. No Monte Carlo
estimate or external numerical connective constant enters this certificate. The argument has not
been formalized in a proof assistant.

\section{Proof of Lemma A}\label{app:lemmaA}

This appendix proves Lemma~\ref{lem:A}. The proof has four parts: A1, energy
(Appendix~\ref{app:A1}); A2, injectivity (Appendix~\ref{app:A2}); A3, counting
(Appendix~\ref{app:A3}); and A4, compatibility (Appendix~\ref{app:A4}). Appendix~\ref{app:A5}
records part A5, the sign-monotonicity constant of \eqref{eq:R}, which is computed rather than
proved by hand, and Appendix~\ref{app:A-summary} lists what is proved by hand and what by computer.

\paragraph{Notation.} We use the notation of Section~\ref{sec:local}. The contour sites of
$\gamma$ are $c_1,\ldots,c_K$ in cyclic order. A segment is written $(c,c')$, from its start site
$c$ to its end site $c'$, and positions on it are numbered as in Section~\ref{sec:arms}. The
window ratio of Section~\ref{sec:lemmaA} at a contour site $c$ is $\rho_c$, and $B$ is the number
of strong sites. Arms have at most $a_{\max}=2$ sites. The graph $H_\gamma$ of crossed edges is
the graph of Section~\ref{sec:gauge}, and an \emph{$H_\gamma$-component} is one of its connected
components.

\subsection{Setting and structure of the proof}\label{app:A-setting}

Let $\Lambda$ be a rectangle of variable sites with plus boundary, equivalently the black-star
gauge boundary in original variables (Section~\ref{sec:gauge}), and $H(\sigma)=-\sum
J_{xy}\sigma_x\sigma_y$. Let $\gamma$ be a simple dual polygon of length $n\ge6$ with edges
$e_0,\ldots,e_{n-1}$ (indices mod $n$), and let $E_\gamma$ be the event that every primal edge
crossed by $\gamma$ has disagreeing endpoint spins. Every crossed primal edge is identified with
its dual edge; $L(e)$ and $R(e)$ denote the left and right endpoints of $e$ relative to the
traversal direction. For $P\subseteq\Lambda$,
\[
\Delta H_\sigma(P)=H(\sigma^P)-H(\sigma)=2\sum_{xy\in\partial P}J_{xy}\sigma_x\sigma_y.
\]
The labelling $e_0,\ldots,e_{n-1}$ may run in either orientation of $\gamma$. The family
$\mathcal A$ depends on it: the split point (the smallest maximizer, counted from the start site
of the segment), the reach (from the start site toward the end site) and the backward-looking
window ratio $\rho_c$ all change when the orientation is reversed, and so does $N_S$. Parts A1--A5
hold for each orientation, because their proofs use only a labelling. A contour sum uses one fixed
orientation per $\gamma$, the counterclockwise one (Section~\ref{sec:arms}).

\begin{afact}[consecutive sides]\label{fact:consec}
Let $n>4$. If two adjacent sides of a site's unit dual square are both crossed, they are
consecutive edges of $\gamma$: they meet at a dual vertex, where $\gamma$ has degree two.
Consequently the crossed sides of a site are either one consecutive block of $1$, $2$ or $3$
edges (single site, corner, U-site), or two opposite sides from non-adjacent indices (a
\emph{contact site}).
\end{afact}

\begin{afact}[same side]\label{fact:side}
Every primal site lies on one side of the cut, so it is on the same side (left or right) of each
of its crossed sides. In particular, the two walls through a contact site are antiparallel.
\end{afact}

\begin{afact}[gain]\label{fact:gain}
For a finite $P$ and $\sigma\in E_\gamma$, each positive crossed edge of $\partial P$ contributes
$-2$ to $\Delta H_\sigma(P)$, and each other edge contributes at most $+2$. Hence
$\Delta H_\sigma(P)\le-4G(P)$, with $G(P)=g(P)-|\partial P|/2$, where $g(P)$ counts the positive
crossed edges of $\partial P$.
\end{afact}

\paragraph{Scope.} Bound \eqref{eq:lemmaA} holds for every $\beta\ge1$: its proof
(Appendix~\ref{app:A4}) uses only $\beta\ge1$, and part Q2 of A2 needs $\beta\ge(\ln4)/4$. The
condition $\beta\ge10^6$ is needed only for the rounded weight \eqref{eq:WA}. Lemma~\ref{lem:A} is
stated for $n\ge16$; the certificate uses it for even $n\ge18$, and shorter polygons are handled
in Section~\ref{sec:patch}. Both \eqref{eq:lemmaA} and \eqref{eq:WA} hold for either labelling of
$\gamma$, with $\rho_c$ and $N_S$ computed in that labelling; the contour sum uses the
counterclockwise one. The weight $W^A_\gamma$ is a product of window-local factors that a finite
transfer matrix computes (Section~\ref{sec:cert}).

\paragraph{Structure.} The proof consists of the following parts.
\begin{itemize}
\item[A1] $\Delta H_\sigma(X)\le-4G(X)$ and $G(X)\ge0$ for every flip set $X$ of $\mathcal A$, and
$G(X)\ge\#\mathrm{amb}(X)+L(X)$ (Appendix~\ref{app:A1}).
\item[A2] Q1: footprints are injective on flip sets (the staircase two-to-one exception is
vacuous); Q2: $m(X)\le4^{\#\mathrm{amb}(X)}$ (Appendix~\ref{app:A2}).
\item[A3] $\operatorname{tr}(\prod_rS_r)\ge\lambda/12$ and $\lambda\ge\prod_c\rho_c$ for the Perron
root $\lambda$, with $\rho_c$ computed from a $W$-edge window (Appendix~\ref{app:A3}).
\item[A4] Strong sites (deletion constant $32$), LSL/RSR motifs (occupancy at least $1/4096$),
caps and Lemma~\ref{lem:S} (interpolation) (Appendix~\ref{app:A4}).
\item[A5] The exact minimum over all $W=9$ local patterns of the ratio of site factors is $0.84$
($0.875$ without the split rule) (Appendix~\ref{app:A5}).
\end{itemize}

\subsection{The arm family}\label{app:A-family}

The family $\mathcal A$ is defined in Section~\ref{sec:arms} by the rules (R1)--(R4). We record the
conventions and facts that the proof uses.

\paragraph{Segments.} Both endpoints of an interior edge of a segment are straight vertices. On an
opposite-sided segment $(c,c')$, the two endpoints of the edge at position $j$ are its
\emph{$c$-side} and \emph{$c'$-side} sites, lying on the sides of $c$ and $c'$ respectively; on a
same-sided segment only the common side $s$ of (R1) is used. In (R1), if $u+1=w$ the two arms touch
and their union is the full row. In (R4), if both sites are on, both are U-sites.

\begin{afact}[interior sites]\label{fact:interior}
A site at an interior position has uncrossed lateral sides (Fact~\ref{fact:consec}). Its crossed
sides are its segment edge and possibly the opposite side, so it is a single or contact site and
never a corner or U-site.
\end{afact}

\paragraph{Tokens.} A site is \emph{covered via} an edge, its \emph{token}: an on corner via both
its edges, an on U-site via its positive edges, and an arm site via the segment edge at its
position. A site covered by two arms (via two opposite sides) has two tokens. The \emph{armed
side} of a position is the side on which (R1)--(R3) can place a token there: the side of $c$ at
position $0$; the side of $c'$ at position $\ell-1$, together with the side of $c$ if reach is
enabled; and at most one side at each interior position.

\begin{alemma}[local exclusions]\label{lem:local}
In every configuration:
\begin{itemize}
\item[\textup{(L1)}] no edge is a token of both its endpoints;
\item[\textup{(L2)}] every positive crossed side of an on corner or U-site is a token;
\item[\textup{(L3)}] an arm site has at most two crossed sides, and its lateral sides are
uncrossed;
\item[\textup{(L4)}] if $\ell\ge2$, the site across position $0$ from $c$ is never covered via
that edge, and the site across position $\ell-1$ from $c'$ is covered via it only by reach, which
requires $c'$ off.
\end{itemize}
For $\ell=1$, position $0$ is also position $\ell-1$, and the site across it from $c$ is $c'$
itself, covered via that edge whenever $c'$ is on; nothing below depends on this case.
\end{alemma}

\begin{proof}
At interior positions at most one side is armed. At position $0$ only $c$ covers via the edge, and
at position $\ell-1$ only $c'$, or the reach site when $c'$ is off. For $\ell=1$, the shared edge
is a token of neither endpoint when both are on, because it is negative. U-site tips lie in no
segment. This gives (L1) and (L4). (L2) is the definition of tokens. For (L3), interior positions
are covered by Fact~\ref{fact:interior}. For the reach site $z$ at position $1$ of a segment with
$\ell=2$, one lateral side of $z$ faces $c$, which is a corner with only two crossed sides. The
other lateral side is the perpendicular at the turn vertex of $c'$ on the side of $c$, that is,
the backward extension of the second edge of $c'$. The polygon has degree $2$ at that vertex,
using the first and second edges of $c'$, so this side is not an edge of $\gamma$.
\end{proof}

\paragraph{Variable sites.} If $E_\gamma\ne\varnothing$, every flip set lies in $\Lambda$
(Section~\ref{sec:arms}). In original variables the black-star gauge boundary is handled by the
gauge map of Section~\ref{sec:gauge}: $\sigma\mapsto\eta\sigma$ is a bijection between the two
boundary-conditioned configuration spaces that preserves the energy and commutes with flips, so
the arguments below apply verbatim in the transformed model.

\paragraph{The count.} In \eqref{eq:trace}, the entries satisfy $S_{00}=1$, $S_{10}=a$,
$S_{01}=b$ and $S_{11}\le ab$. Also $a\le a_{\max}+1$, since with reach $a=2$ at $\ell=2$, and
$b\le a_{\max}+1$.

\paragraph{What is not in $\mathcal A$.} Arms on both sides of the same interior position of an
opposite-sided segment are excluded by (R2). Reach at $\ell\ge3$ is excluded: at $\ell=3$ a straight
contact wall can end a traversal at the reach site, and the proof of Q1 (Appendix~\ref{app:A2})
fails. Arms of U-sites are excluded, and longer arms, $a_{\max}=3$, are not treated.

\begin{aremark}[a non-injective variant]\label{rem:variant}
Consider the variant of $\mathcal A$ that arms both sides of every segment: in an opposite-sided
segment $(c,c')$ the forward arm of $c$ may reach position $\ell-1$ and the back arm of $c'$ may
reach position $1$, and touching configurations are merged. It is not injective. Take the
boundary of the polyomino $\{(1,1),\ldots,(1,6),(2,1),(0,6)\}$: $n=18$, all crossed bonds
positive, clockwise orientation (interior on the right). The bar $(1,1),\ldots,(1,6)$ is a
width-one corridor. Its left wall is an opposite-sided segment from the bar-side corner $(1,1)$ to
the exterior corner $(0,5)$, and its right wall is an opposite-sided segment from the bar-side
corner $(1,6)$ to the exterior corner $(2,2)$; both walls have length $5$. The two configurations
with two-sided arms
\[
\begin{aligned}
X_1&=\{(1,1),(1,2),(2,2),(1,6),(1,5),(1,4),(0,5),(0,4),(0,3)\},\\
X_2&=\{(1,1),(1,2),(1,3),(2,2),(2,3),(2,4),(1,6),(1,5),(0,5)\}
\end{aligned}
\]
have equal footprints: $X_1\triangle X_2$ is the union of the two $H_\gamma$-components
$\{(0,y),(1,y),(2,y)\}$, $y=3,4$, which pass through the contact sites $(1,3)$ and $(1,4)$. The
collision is not absorbed, since $2G(X_1)=2G(X_2)=0$. At spin level, for $\sigma\in E_\gamma$
(interior $-$), the configuration $\sigma'=\sigma^{X_1\triangle X_2}$ is also in $E_\gamma$, and
$\sigma^{X_1}=\sigma'^{X_2}$. The flip-sum bound for this variant therefore double-counts. An
exhaustive search over polygons of perimeter at most $18$, with $256$ sign patterns per polygon,
together with partial searches over perimeter $20$ and random shapes, found such collisions in
$4$ distinct polygons ($n=18,20,30,38$). Non-injectivity of this variant does not rule out some
other injective family of the same size.
\end{aremark}

\subsection{A1: energy}\label{app:A1}

Fix a configuration $\delta$ with flip set $X$. Choose one covering arm for every arm site, by a
fixed rule (for example, the arm of the segment with the smaller index). Its \emph{tether} is the
lattice edge to the preceding site of that arm, toward the corner.

\emph{Tethers are distinct uncrossed internal edges.} They are lateral sides (L3), hence uncrossed.
Two sites could share a tether only if each lay on the other's chosen arm. Arms are contiguous from
their corners, so both sites would then lie on both arms, and the fixed rule selects the same arm
for both, a contradiction.

Write $\mathrm{pc}(x)$ for the number of positive crossed sides of $x$. Let $\mathrm{pc}_{\rm int}$
and $o_{\rm int}$ count the internal edges of $X$ that are, respectively are not, positive crossed,
and let $e_{\rm int}=\mathrm{pc}_{\rm int}+o_{\rm int}$. From $|\partial X|=4|X|-2e_{\rm int}$ and
$g(X)=\sum_{x\in X}\mathrm{pc}(x)-2\mathrm{pc}_{\rm int}$,
\begin{equation}\label{eq:A1-G}
G(X)=\sum_{x\in X}(\mathrm{pc}(x)-2)+o_{\rm int}-\mathrm{pc}_{\rm int}.
\end{equation}
Corners and U-sites that are on have $\mathrm{pc}=2$ exactly, since they are flippable. An arm site has
$\mathrm{pc}\ge1$, because its token edge is positive. By distinctness of tethers,
$o_{\rm int}\ge\#(\text{arm sites})$.

\emph{Charging.} Let $e$ be an internal positive crossed edge. By (L1) it is a non-token side of
some endpoint $w$. By (L2), $w$ is an arm site. By (L3) and the existence of at least one token,
$w$ has at most one non-token crossed side. Charge $e$ to $w$. If $e$ is a non-token side of both
endpoints, charge it to an endpoint that is covered via $e$ in no configuration with flip set $X$.
This choice matters only for the refinement below: when one endpoint of $e$ is ambiguous, the
proof of the Claim below shows that the other endpoint is such a site. The charging is injective,
and $\mathrm{pc}(w)-1\ge1$. Therefore
\begin{equation}\label{eq:A1-charge}
G(X)\ge\sum_{\text{arm sites }x\text{ not charged}}(\mathrm{pc}(x)-1)
+(o_{\rm int}-\#\text{tethers})\ge0.
\end{equation}

\emph{Refinement.} Call $x\in X$ \emph{ambiguous} if two configurations with the same flip set $X$
cover $x$ via different edges. Such an $x$ has two positive crossed sides $e$ and $f$.

\emph{Claim.} Neither $e$ nor $f$ is charged to $x$.

\emph{Proof of the Claim.} Suppose $e$ is internal, and let $y$ be its other endpoint. If $e$ is at
an interior position, at most one side is armed there, and $x$ can be covered via $e$, so $y$ is
never covered via $e$. If $e$ is at position $\ell-1$ of a segment with $\ell=2$ ($x$ the reach
site, $y=c'$), then $c'\in X$ would forbid the reach in every configuration with flip set $X$,
since contour-site states are determined by $X$; that contradicts the ambiguity of $x$. So $e$ is
always a non-token side of $y$, and the charge goes to $y$. Moreover $y$ has no second optional
side, so $y$ is not ambiguous.\qed

Let $L(X)$ be the number of LSL/RSR motifs with both turn sites in $X$. For each, the edge between
the two turn sites is an uncrossed internal edge that is not a tether. For $n>6$ distinct motifs
give distinct edges: two motifs sharing one edge force $\gamma$ to be the boundary of a $1\times2$
rectangle ($n=6$), where \eqref{eq:G} fails. (Take the polygon through the dual vertices
$(0,0),(1,0),(1,1),(1,2),(0,2),(0,1)$, counterclockwise, with edge signs $-,+,-,+,+,+$, and let
$X$ consist of both U-sites: then $G=1$, $\#\mathrm{amb}=0$ and $L=2$.) Hence, for $n>6$,
\eqref{eq:G} holds.

\subsection{A2: injectivity}\label{app:A2}

\paragraph{Footprint reduction.} For a flip set $X$, let its \emph{footprint} $\Phi(X)$ be the set
of crossed edges with exactly one endpoint in $X$. For $\sigma,\sigma'\in E_\gamma$,
$\sigma^X=\sigma'^{X'}$ holds if and only if $\Phi(X)=\Phi(X')$ and
$\sigma'=\sigma^{X\triangle X'}$. Indeed, the crossed edges with exactly one endpoint in
$D:=X\triangle X'$ are exactly those in $\Phi(X)\triangle\Phi(X')$. So $\Phi(X)=\Phi(X')$ if and
only if $D$ is a union of $H_\gamma$-components, and in that case $\sigma^D\in E_\gamma$ and
$\sigma^X=(\sigma^D)^{X'}$.

\begin{aproposition}[Q1]\label{prop:Q1}
Let $\gamma$ not be a staircase polygon, that is, one all of whose segments have length $1$. If
$X$ and $X'$ are flip sets of $\mathcal A$ with $\Phi(X)=\Phi(X')$, then $X=X'$.
\end{aproposition}

Let $D:=X\triangle X'\ne\varnothing$. It is a union of $H_\gamma$-components, and every site of
$D$ lies in $X\cup X'$, hence is \emph{claimable}: a flippable corner or U-site, an interior arm
site on the armed side, or a reach site.

\begin{alemma}[reach sites are not interior contacts]\label{lem:reach-contact}
Let $z$ be the reach site of a segment $(c,c')$ with $\ell=2$, with reach edge $e^*$, the first
edge of $c'$. Then the side of $z$ opposite $e^*$ is not an edge at an interior position of any
segment.
\end{alemma}

\begin{proof}
Suppose it is. By Fact~\ref{fact:interior}, that segment continues straight past $z$. In
particular it runs along the far side of $c$, since $c$ and $z$ are lateral neighbours. That side
of $c$ is adjacent to the first edge of $c$, so by Fact~\ref{fact:consec} $c$ would be part of a
U-site, not a corner.
\end{proof}

\begin{alemma}[no interior arm site in $D$]\label{lem:no-interior}
$D$ contains no interior arm site.
\end{alemma}

\begin{proof}
Let $x_0\in D$ be an interior arm site at position $j_0$ of a segment $r_0$, and let $y_1$ be the
other endpoint of that edge; $y_1\in D$. The site $y_1$ lies on the unarmed side of an interior
position, so it is not covered via that edge. By Fact~\ref{fact:interior} it is neither a corner
nor a U-site. It must therefore be covered via its opposite side $f_1$, which lies in a segment
$r_1$ at a position $j_1$ where the side of $y_1$ is armed.
\begin{itemize}
\item $f_1$ cannot be a U-site tip, because a tip is a token only of its U-site.
\item $j_1$ cannot be position $0$ or $\ell-1$ with $y_1$ a corner, since $y_1$ has opposite
crossed sides.
\item $j_1$ cannot be a reach position, by Lemma~\ref{lem:reach-contact}.
\end{itemize}
So $j_1$ is interior, and $y_1$ is an interior arm site of $r_1$. Repeating the step gives distinct
sites $x_0,y_1,y_2,\ldots$ of $D$ on one straight line, which is impossible.
\end{proof}

\begin{alemma}[$o_2$ is never a reach site]\label{lem:o2}
Let $c$ be a corner or U-site. The site $o_2(c)$ across the last edge $g$ of $c$ (position $0$ of
the next segment) is not a reach site.
\end{alemma}

\begin{proof}
Suppose $o_2(c)=z$ is the reach site of a segment $(\tilde c,\tilde c')$ with $\ell=2$, with reach
edge $e^*$ opposite $g$. By Fact~\ref{fact:side}, $g$ and $e^*$ are antiparallel. The edge $g$
ends at the vertex $v_*$ on the far line between $z$ and $\tilde c$. At $v_*$, $\gamma$ cannot
continue straight, because then the far side of $\tilde c$ would be crossed and $\tilde c$ would be
a U-site (Fact~\ref{fact:consec}). Nor can $\gamma$ turn toward the run, because that would cross
the lateral side of $\tilde c$ and again make $\tilde c$ a U-site. So $\gamma$ turns away. Then the
square of $c$ has $\gamma$-edges on three consecutive sides: the turn of $c$ at the start of $g$,
$g$ itself, and the turn at $v_*$. If $c$ is a corner, $c$ is a U-site with tip $g$, contradicting
that $g$ is the last edge of $c$. If $c$ is a U-site, its square already carries its three sides,
ending with $g$, and the edge after $v_*$ is a fourth $\gamma$-edge on it; then $\gamma$ is the
boundary of that unit square and $n=4$, again a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Q1}]
$D$ contains no interior arm site (Lemma~\ref{lem:no-interior}). If $D$ contains a reach site $z$,
the corner $c'$ across its reach edge lies in $D$. Either way $D$ contains a corner or U-site $c$.
Now $o_2(c)\in D$, so $o_2(c)$ is claimable. It is not an interior arm site
(Lemma~\ref{lem:no-interior}) and not a reach site (Lemma~\ref{lem:o2}), so it is a corner or
U-site. Its crossed sides are consecutive and include $g$, which forces the next segment to have
$\ell=1$, with $o_2(c)$ equal to its end site. (When the next segment has $\ell\ge2$, (L4) also
says that $o_2(c)$ is not covered via $g$; the argument does not need this.) Iterating around
$\gamma$, all segments have $\ell=1$, contradicting the hypothesis.
\end{proof}

\paragraph{Staircase polygons.} Here there are no arms, and the iteration above shows that $D$
contains every site. So $X'$ is the complement of $X$, and each footprint class has at most $2$
flip sets. The distinct-footprint subfamily has size at least $|\mathcal A|/2$.

The staircase exception is in fact vacuous, so Q1 holds for every polygon. A staircase polygon has
no arms and no reach sites. If $D$ contained a U-site, the site across its tip would lie in the
same $H_\gamma$-component, hence in $D$. By Fact~\ref{fact:consec} a crossed side of that site
adjacent to the tip would be consecutive to the tip on $\gamma$, but the two neighbours of the tip
on $\gamma$ are sides of the U-site. So its crossed sides are the tip and possibly the opposite
side: it is a single or contact site, not a corner or U-site, and it cannot be claimed. So $D$
would contain only corners and, by the iteration, every site. Then consecutive corners share an
edge and turn in opposite directions (equal turns would form a U-site), so the net turning of
$\gamma$ would be $0$ rather than $\pm4$. Hence $D=\varnothing$. The factor $1/2$ in the flip-sum
bound below and the factor $2$ in $24=2\cdot12$ of \eqref{eq:lemmaA} can therefore be dropped,
which gives $12$ in place of $24$. Either constant only multiplies a summable majorant; the
certificate keeps $24$.

\paragraph{Q2: several configurations with one flip set.} Given a flip set $X$, the states of the
contour sites are determined by $X$, because corners and U-sites are never arm sites
(Fact~\ref{fact:interior} and (L3)). A configuration with flip set $X$ is therefore the tuple of
arm choices of all segments. For a segment $r$, let $T_r\subseteq X$ be the sites covered via
$r$.
\begin{itemize}
\item \emph{Distinct choices give distinct $T_r$.} On opposite-sided segments, $T_r$ restricted to
the positions of $c$ is the arm of $c$, and restricted to those of $c'$ it is the arm of $c'$. On
same-sided segments the touching choices were merged.
\item \emph{Varying sites are ambiguous.} Let $V_r$ be the sites of $X$ on the armed side of $r$
whose membership in $T_r$ varies among configurations with flip set $X$. They are covered via $r$
in one configuration and via their opposite side in another, so $V_r\subseteq\mathrm{amb}(X)$.
Moreover $T_r$ is determined by $T_r\cap V_r$.
\end{itemize}
Every ambiguous site lies in $V_r$ for at most two segments, one for each of its crossed sides. So
the number of configurations with flip set $X$ satisfies, by \eqref{eq:G},
\begin{equation}\label{eq:A2-m}
m(X)\le\prod_r2^{|V_r|}\le4^{\#\mathrm{amb}(X)}\le e^{4\beta G(X)}
\qquad(\beta\ge(\ln4)/4).
\end{equation}

\paragraph{The flip-sum bound.} Let $\mathcal P$ be the set of distinct flip sets, one per
footprint class by Q1. The standard injection argument, with $\Delta H_\sigma(X)\le-4G(X)$ on
$E_\gamma$, gives
\[
\mu(E_\gamma)\le\Bigl[\sum_{X\in\mathcal P}e^{4\beta G(X)}\Bigr]^{-1}.
\]
Then \eqref{eq:A2-m} gives
\[
\sum_Xe^{4\beta G(X)}\ge\sum_Xm(X)e^{4\beta L(X)}=\sum_{\delta\in\mathcal A}e^{4\beta L(X(\delta))},
\]
with an extra factor $1/2$ on staircase polygons, which is vacuous as shown above.

\subsection{A3: counting}\label{app:A3}

\begin{alemma}[cone lemma]\label{lem:cone}
Let $S$ be a segment matrix into $c'$, with $b=S_{01}$. For every $u\ge0$, the vector $uS$ lies in
the cone $C_{c'}=\{u_1\le b\,u_0\}$.
\end{alemma}

\begin{proof}
$(uS)_1=u_0b+u_1S_{11}\le b(u_0+u_1a)=b(uS)_0$, because $S_{11}\le ab$. In every case
$S_{11}\le S_{10}S_{01}=ab$; with reach, $a=S_{10}=2$ already counts the reach option and
$S_{11}=b$.
\end{proof}

Note that $b\le a_{\max}+1$ for a corner, $b\le1$ for a U-site, and $b=0$ for an unflippable site.

\paragraph{Perron telescoping.} Let $M=S_{r_1}\cdots S_{r_K}$, and let $u^*\ge0$ be a Perron
vector, $u^*M=\lambda u^*$. Put $u_k=u^*S_{r_1}\cdots S_{r_k}$. By the cone lemma, $u_k$ lies in
the cone $C_k$ of the corresponding site, and so does $u_0=\lambda^{-1}u_K$. Therefore
\[
\lambda=\prod_k\frac{|u_k|_1}{|u_{k-1}|_1}\ge\prod_k\rho_k,
\]
whenever each $\rho_k$ is a lower bound for the step ratio valid for all past vectors in the cone.

\paragraph{Closure.} Let $M$ be based at any site with forward count $a_0\le a_{\max}+1$ and
backward count $b_0\le a_{\max}+1$. Then $e_1S\le a_0\,e_0S$ entrywise ($a\le a_0$ and
$S_{11}\le a_0b$) gives $M_{1j}\le a_0M_{0j}$, and the cone lemma, applied to the last factor,
gives $M_{i1}\le b_0M_{i0}$. Hence
\[
\lambda\le\max\text{ row sum}\le(1+b_0)\max(1,a_0)M_{00}\le12\operatorname{tr}M.
\]
With \eqref{eq:trace} this gives \eqref{eq:count}.

\paragraph{Window ratio.} The ratio $\rho_c$ of Section~\ref{sec:lemmaA} is charged at the step at
which the first turn of $c$ is window turn $W-2$; the site $c$ is then fully typed, and a U-site
is typed when both of its turns are visible. Let $c_0,\ldots,c_j=c$ be the visible sites.
\begin{itemize}
\item \emph{Several visible sites.} $\rho_c$ is the minimum of $|uPS|_1/|uP|_1$ over the two
extreme rays $u\in\{(1,0),(1,A_b)\}$, where $P$ is the product of the visible segment matrices
before the last one, $S$ is the last one, and $A_b=a_{\max}+1$ if $c_0$ is a corner and $A_b=1$ if
it is a U-site.
\begin{itemize}
\item If $c_0$ is of known type, that is, not a corner at window turn $1$, the ray $(1,A_b)$ is
dropped if $c_0$ is unflippable; a strong site counts as unflippable.
\item If $c_0$ is a corner at window turn $1$, it may be the second half of an invisible U-site.
Both types are tried, each with $c_0$ treated as flippable and both rays kept, whatever the signs
of its two visible edges, and $\rho_c$ is the minimum over the four (type, ray) pairs. In
particular, a corner at window turn $1$ whose two visible edges are negative is unflippable under
either type, yet it keeps both rays. This is the rule the certificate implements. The stricter
reading, which treats such a $c_0$ as unflippable with the ray $(1,0)$ only, is also valid. It
gives a larger $\rho$ in $448$ of the $2{,}082{,}304$ window and sign cases and a different matrix
($64{,}094{,}432$ rows at memory 13 and $464{,}454{,}768$ rows at memory 15), to which the witness
of Certificate~\ref{cert:main} does not apply.
\end{itemize}
\item \emph{Only $c$ visible.} The segment into $c$ has $\ell\ge W-2\ge7$, so arms from its two
ends cannot meet and $S_{11}=ab$. Then $\rho_c=1+b$: every $u$ gives ratio at least $1+b$ when
$a\ge1$.
\end{itemize}
A linear-fractional function on a cone is minimized at an extreme ray. Each $\rho_c$ is therefore a
valid lower bound for the true Perron step ratio, and \eqref{eq:count} holds. For a corner $c_0$
at window turn $1$ the argument is as follows. The true type of $c_0$ is a corner or a U-site, and
its true flippability is determined by the invisible data.
\begin{itemize}
\item If $c_0$ is truly flippable, its true (type, cone) pair is among the pairs tried.
\item If $c_0$ is truly unflippable (always the case when both visible edges are negative), its
true cone is the ray $(1,0)$, and only row $0$ of the first segment matrix enters. That row
depends on $c_0$ only through the split point of (R2), the smallest maximizer of
$(1+a(s))(1+b(s))$. Here $a(s)=0$ for every $s$ if $c_0$ is unflippable and $a(s)=1$ for every
$s$ if it is a flippable U-site, so both give the same split. Reach needs $c_0$ to be a flippable
corner, and row $0$ of (R1) and (R4) does not involve $c_0$. So the flippable-U trial with the ray
$(1,0)$ reproduces the true value.
\end{itemize}
In both cases the minimum over the tried pairs is at most the true bound. An exhaustive exact check
over all $513{,}024$ window and sign cases with such a $c_0$ (every hidden hypothesis: a corner, or
a U-site whose invisible edge is positive or negative) found the implemented $\rho_c$ at most the
true value in every case, with equality attained. This computation confirms the argument just
given; it is not an input of the proof.

\subsection{A4: compatibility}\label{app:A4}

\paragraph{Strong sites.} Let $T$ be the larger checkerboard class of strong sites, with
$k=|T|\ge B/2$. Let $\mathcal A_T$ be the configurations in which no edge of a $T$-site is a token.
This forbids the reach of a segment with $\ell=2$ ending at a $T$-site, and the on-state of an
$\ell=1$ neighbour sharing a positive edge of a $T$-site.

\emph{Energy with $T$.} Take $\delta\in\mathcal A_T$. The sets $T$ and $X$ are disjoint, since
strong sites are never on and never arm sites, and $T$-sites are pairwise non-adjacent. A positive
crossed edge between $T$ and $X$ is a non-token side of its $X$-endpoint, which is an arm site by
(L2). Charging it there, exactly as in \eqref{eq:A1-charge}, gives
\[
\Delta H(T\cup X)\le-4k-4G_T(X),\qquad G_T(X)\ge\#\mathrm{amb}_T(X)+L(X)\ge0,
\]
where $\mathrm{amb}_T$ is ambiguity within $\mathcal A_T$.

\emph{Injectivity with $T$.} $T$ is fixed, so injectivity reduces to $\mathcal A_T\subseteq\mathcal A$.

\emph{Deletion cost.} For each $s\in T$, the map ``drop the reach toward $s$; turn off the $\ell=1$
neighbours of $s$'' sends $\mathcal A$ into configurations valid at $s$. A turned-off $\ell=1$
neighbour also loses its arm on its other segment, as in the motif repair below. Each fibre has
size at most $2(a_{\max}+2)^2=32$. Indeed, on the side before $s$ the preimage either had the reach
toward $s$ or not ($2$ choices), or had the $\ell=1$ neighbour off or on with one of at most
$a_{\max}+1$ arms on its other segment ($a_{\max}+2$ choices); on the side after $s$ only the
$\ell=1$ neighbour case arises ($a_{\max}+2$ choices). So the fibre is at most
$\max(2,a_{\max}+2)\cdot(a_{\max}+2)=16\le32$, and the value $16$ occurs in examples with
width-one corridors. Composing over $s\in T$ gives $|\mathcal A_T|\ge32^{-k}|\mathcal A|$.

\paragraph{LSL/RSR motifs.} Consider a motif whose turn sites $c_i$ and $c_{i+1}$ are neither
strong nor an $\ell=1$ neighbour of $T$. Force $c_i$ and $c_{i+1}$ on: the segment
$(c_i,c_{i+1})$ takes its unique both-on choice ($\ell=2$, same side); the back arm of $c_i$ and
the forward arm of $c_{i+1}$ are set empty; and the adjacent segments are repaired, an $\ell=1$
neighbour sharing a positive edge being turned off and a reach toward $c_i$ or $c_{i+1}$ being
dropped. The map changes only the on/off states of $c_{i-1},c_i,c_{i+1},c_{i+2}$ and the arm
choices of one segment on each side; the choice on $(c_i,c_{i+1})$ is unique. On the side of $c_i$
that segment is $(c_{i-1},c_i)$ if its length is at least $2$. If it has length $1$, the shared
edge is the first edge of $c_i$, which is positive, so $c_{i-1}$ is turned off. This removes the
back arm of $c_{i-1}$ on the segment $(c_{i-2},c_{i-1})$, while $(c_{i-1},c_i)$ has no arms; the
changed segment is then $(c_{i-2},c_{i-1})$. The same holds on the side of $c_{i+1}$, with
$(c_{i+1},c_{i+2})$, or $(c_{i+2},c_{i+3})$ if $(c_{i+1},c_{i+2})$ has length $1$. A segment has
at most $(a_{\max}+2)^2=16$ arm choices and a site $2$ states, so each fibre has size at most
$2^4\cdot16^2=4096$. If the repaired choice on $(c_{i-1},c_i)$ is a touching pair, it is replaced
by the canonical one. The uniform occupation of the motif in $\mathcal A_T$ is therefore at least
$\theta=1/4096$.

\emph{Counting motifs.} Motifs with a strong turn site number at most $B$, because a strong site
has one uncrossed side and, for $n>6$, distinct motifs use distinct uncrossed edges (as in
\eqref{eq:G}). Motifs with a turn site forced off by $T$ number at most $4k$. So at least
$N'\ge N-B-4k$ motifs remain, and Jensen's inequality gives
\[
\sum_{\delta\in\mathcal A_T}e^{4\beta L}\ge|\mathcal A_T|\,e^{4\beta\theta N'}.
\]

\paragraph{The combined bound.} Combine the flip-sum bound of Appendix~\ref{app:A2}, the deletion
cost and the motif occupation. With $k\ge B/2$, and since $32e^{-4\beta(1-4\theta)}\le1$ for
$\beta\ge1$,
\[
\mu(E_\gamma)\le\frac{2e^{-4\beta k}\,32^k\,e^{-4\beta\theta(N-B-4k)}}{|\mathcal A|}
\le24\prod_c\rho_c^{-1}e^{-4\beta\theta N}\bigl[\sqrt{32}\,e^{-2\beta(1-6\theta)}\bigr]^B,
\]
where $24=2\cdot12$ comes from the staircase factor and \eqref{eq:count}. This proves
\eqref{eq:lemmaA}. The staircase factor is vacuous, so \eqref{eq:lemmaA} also holds with $12$ in
place of $24$.

\paragraph{Caps, Lemma S and the interior flip.} The cap bound \eqref{eq:cap} and the bound
\eqref{eq:lemmaS} of Lemma~\ref{lem:S} are separate injections. As in Section~\ref{sec:interp},
they combine by weighted geometric mean with exponents $c\delta$ and $c\delta_S$; the interior-flip
(Peierls) bound takes exponent $1-c$, with $c=1-t/(2\beta)$, and \eqref{eq:lemmaA} takes exponent
$c'=c(1-\delta-\delta_S)$. With the parameters of Section~\ref{sec:interp} ($\beta_0=10^6$,
$\delta=10^{-4}$, $\delta_S=6\cdot10^{-4}$), $c'\ge0.999299$, and the site factor becomes
$\rho_c^{-c'}$. The rounding conditions are those of Section~\ref{sec:interp}. The cap condition
$\beta c\delta\ge96$, the Lemma~\ref{lem:S} condition on $4\beta c\delta_S/K_W$, and the
conditions $\beta\ge1$ and $e^{-2}<x<1$ are unchanged. The conditions for the degree-dependent bound
of the earlier version (Section~\ref{sec:prior}), which \eqref{eq:lemmaA} replaces, are replaced
by $c'\ge c_r$ with $\hat\rho_c\ge\rho_c^{-c_r}$, which is enough since $\rho_c\ge1$, and by the
strong and motif conditions: the strong factor $(\sqrt{32}\,e^{-2\beta(1-6\theta)})^{c'}$ and the motif factor
$e^{-4\beta\theta c'}$ are far below $h=10^{-40}$ and $z=10^{-8}$ at $\beta\ge10^6$, the motif
factor being at most $e^{-970}$. The constant $24$ multiplies the whole contour majorant. It does
not affect summability or the dominated-convergence step of Section~\ref{sec:patch}, which needs
only a summable majorant and pointwise convergence of $\min(f_\beta(S_\gamma),24W^A_\gamma)$, with
$W^A_\gamma$ in the counterclockwise orientation.

\subsection{A5: sign monotonicity}\label{app:A5}

The star comparison of Section~\ref{sec:star} needs, for each bond $e$ of $\gamma$,
$W^A_\gamma(J_e=-1)/W^A_\gamma(J_e=+1)\ge R$ with $1-3/R-1/R^3>0$, which holds for $R\ge3.2$. The
tilt contributes exactly $x^{-2}$. Of the remaining factors, $h^B$, $z^N$,
$z_{\rm cap}^{N_{\rm cap}}$ and $z_S^{N_S}$ are nonincreasing under a change from $-$ to $+$; under
$\mathcal A$ a strong site only arises from a flippable U-site gaining a positive edge, and $h$ is
charged at the step at which the U-site is typed. In $\prod_c\hat\rho_c$, a sign change alters only
the $W$ window factors whose window contains $e$.

\paragraph{The minimization.} A min-product dynamic program over all sliding sequences of $W$
consecutive windows that are simple and geometrically consistent, a superset of the local patterns
of polygons with $n\ge W$, computes
\[
\min\prod_{k=0}^{W-1}\frac{F(\text{window}_k\text{ with }e\text{ negative})}
{F(\text{window}_k\text{ with }e\text{ positive})}
\]
for the full step factor $F$ of $\mathcal A$ (split rule, reach, $h$, $z$, $z_{\rm cap}$), with the
unrounded site factors $\rho_c^{-1}$. In floating point the minimum is $0.840000$, and it is
unchanged with the factor $z_S$, which only helps. For the non-injective variant of
Remark~\ref{rem:variant} it is $0.875$. Raising the site part to a power $c'<1$ can only raise a
ratio below $1$.

\paragraph{Dependence on $h$.} The constant $0.84$ needs the strong-site factor $h$ to be tiny.
Under $\mathcal A$, a sign change from $-$ to $+$ that creates a strong site makes a flippable
U-site unflippable in the chain. This removes the on-state of the U-site from the count, which
typically lowers its window ratio $\rho_c$ and so raises its factor $\hat\rho_c$; only the factor
$h$ compensates. With $h=1$ the minimum is exactly $1/4$. Any rounding must keep $h$ tiny;
$h=10^{-40}$ is used.

\paragraph{Exact computer verification.} The constant is an exact finite minimization, verified
by computer and not by hand. A certificate with rational rounded factors must rerun the dynamic
program on its own rational table. On the certificate's table (with $h=10^{-40}$ and
$z=z_{\rm cap}=z_S=10^{-8}$), two separately written programs return in exact rational arithmetic
the identical minimum $r_{\min}$ of \eqref{eq:R},
\[
r_{\min}=\frac{150199659974067527684884603713808432267638333}
{178787273959730501343076863514360728160672360}\approx0.8401026\ge\frac{21}{25};
\]
with exponent $1$ they return exactly $21/25$. The certificate programs check this value
(Section~\ref{sec:interp} and Appendix~\ref{app:cert}). Hence
$W^A_\gamma(J_e=-1)/W^A_\gamma(J_e=+1)\ge0.84x^{-2}$, which is at least $10.3$ for $x\le0.285$
and at least $3.36$ for $x\le0.5$. Both conditions of the star comparison hold, and the weight is
strictly decreasing in each sign. The favourable-patch conditioning and the extension from $p_0$
to $p\ge p_0$ (Lemma~\ref{lem:endpoint}) therefore go through.

\subsection{What is proved by hand and by computer}\label{app:A-summary}

Proved by hand, for the family $\mathcal A$:
\begin{itemize}
\item A1, energy with arbitrary contacts: \eqref{eq:A1-G}, \eqref{eq:A1-charge} and \eqref{eq:G}.
\item A2: Q1 for all non-staircase polygons, via straight traversals and the $o_2$ argument; the
factor $2$ on staircase polygons, which is vacuous, so that Q1 holds for every polygon; and Q2,
with $m(X)\le4^{\#\mathrm{amb}(X)}$ absorbed by the gain.
\item A3: the exact trace formula, the cone lemma, the Perron telescoping, the closure constant
$12$, and validity of the window ratio including the uncertain oldest site, in the implemented
form.
\item A4: strong-site deletion (fibre at most $32$), motif occupancy (at least $1/4096$), the
combined bound \eqref{eq:lemmaA}, and interpolation with caps, Lemma~\ref{lem:S} and the
interior-flip bound under the parameters of Section~\ref{sec:interp}.
\item Variable sites in rectangular boxes and the black-star gauge boundary.
\end{itemize}
Verified by computer, not by hand: the constant of A5. It is an exact finite minimization; on the
certificate's rounded table it is $r_{\min}\approx0.8401026\ge21/25$, computed by two separately
written programs, and it needs $h$ tiny.

\section*{Data availability}

\dataavailability

\end{document}